\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{graphicx,booktabs,array}
\usepackage{enumitem}
\usepackage{aliascnt}
\usepackage[numbers,sort&compress]{natbib}

\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Limit Cycles under Concave Per-Capita Growth},
pdfauthor={Zhenyu Sun},
pdfsubject={Exact global cycle counts, polynomial degree, finite jets, and strictly concave predator-prey growth}}
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,d}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\title{\bfseries Limit Cycles under Concave Per-Capita Growth}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle
\vspace{-0.5em}
\begin{abstract}
We study predator--prey systems with a fixed globally linear functional
response and a strictly concave prey per-capita growth rate. For every
$N\ge1$ and $K\ge2$, we construct a growth polynomial of degree
$2N+2\lceil K/2\rceil+2$ with exactly $N$ positive periodic orbits,
all hyperbolic. The construction retains a chosen center $K$-jet and
the low-density growth rate and carrying capacity of its limiting
profile, subject to an explicit relation between the center height and
curvature. A limiting Lyapunov function and return-map estimates at
three amplitude scales exclude additional cycles. A dissipative
extension gives exact global counts with prescribed limiting center
energies. We also prove that profiles with at least $N$ hyperbolic cycles
are $C^2$-dense in the admissible class, while preserving the entire germ
at the maximum and both ecological endpoint values. The first nonzero
canonical odd term determines the sharp differentiability threshold.
Further results give parity restrictions for fixed focus jets, degree
lower bounds, quantitative polynomial approximation under concavity and
interpolation constraints, and amplitude and multiplicity interpolation
by Abelian integrals. Finally, a single smooth strictly concave profile
has infinitely many nested hyperbolic cycles converging to coexistence.
\end{abstract}


\section{Introduction and main results}
\label{sec:introduction}

Consider
\begin{equation}\label{eq:original}
 \dot x=x\bigl(\alpha(x)-\beta y\bigr),\qquad
 \dot y=y(k\beta x-m),\qquad k,m,\beta>0.
\end{equation}
Throughout the paper the three constants are fixed. The function
$\alpha$ is the prey \emph{per-capita} growth rate; the total prey growth
in the absence of predation is $x\alpha(x)$. This distinction matters for
shape assumptions. Put
\[
 a=\frac{m}{k\beta}.
\]
If $\alpha(a)=c>0$, the unique positive equilibrium is
$E_c=(a,c/\beta)$.

Svirezhev's ICM report \cite[p.~1682]{Svirezhev1984} asks whether
\eqref{eq:original}, with a single-peaked growth rate, can possess a third,
a fourth, or further limit cycles. In one regime, a subcritical Hopf
bifurcation combined with the global phase portrait yields a two-cycle
configuration. The question concerns a globally
linear response $\beta x$. In some later ecological literature the name
Holling I also denotes a linear response followed by saturation; we use
the explicit expression $\beta x$ throughout.

Multiple cycles have been constructed under several ecological shape
constraints. Kuang \cite{Kuang1988} constructs a Gause-type system with a
strictly concave prey isocline and at least three cycles. Wrzosek
\cite{Wrzosek1990} obtains arbitrarily many cycles with a unimodal total
prey-growth function and a concave functional response. Zegeling and Kooij
\cite{ZegelingKooij2021} compare center, Hopf, and singular perturbation
mechanisms in broader response families. These results motivate studying
the restrictions imposed by fixing the response while retaining strong
shape conditions on the actual per-capita growth.

Our methods use established planar theory. The energy-coordinate
reduction is the generalized Filippov transformation studied by Gasull
and Guillamon \cite{GasullGuillamon1995}; their paired-branch criteria
include the center and nonoscillation principles used below. The
construction of multiple cycles through Abelian integrals has a direct
predecessor in Gasull, Guillamon, Li, and Zhang
\cite{GasullGuillamonLiZhang1996}. The global zero bound in
\cref{sec:moments} is an explicit application of Gavrilov and Iliev
\cite{GavrilovIliev2003}. The results developed here concern simultaneous
preservation of the fixed predator equation, concavity, local data,
ecological endpoint values, and prescribed oscillations. Our explicit
degree theorem uses only harmonic moments and a global Lyapunov argument.
The Gavrilov--Iliev theorem enters the separate problem of interpolation
throughout the regular annulus of an explicit center.

\begin{definition}\label{def:admissible}
An admissible single-peaked profile at $a$ is a function
$\alpha\in C^\infty([0,\infty))$ satisfying
\[
 \alpha(0)>0,\quad
 \alpha'(x)>0\ (0<x<a),\quad
 \alpha'(a)=0,\quad
 \alpha''(a)<0,\quad
 \alpha'(x)<0\ (x>a),
\]
and having a zero $x_1>a$. It is \emph{strictly concave} if
$\alpha''(x)<0$ for all $x\ge0$.
\end{definition}
For a strictly concave profile, the right-hand zero exists automatically:
$\alpha'$ is negative and decreasing to the right of $a$, so
$\alpha(x)\to-\infty$. Its positive zero is unique.

Our first result combines an exact global count with an explicit degree.
For $\theta>0$ define the analytic germ at $a$
\[
 C_\theta(x)=c-\theta m\left(\frac xa-1-\log\frac xa\right).
\]
This is a center profile in the canonical coordinates used below.
For functions defined near $a$, $j_a^K$ denotes equality of derivatives
through order $K$ at $a$.
Polynomial degrees in this paper refer to the growth function $\alpha$;
a growth polynomial of degree $D$ gives a polynomial vector field of
degree $D+1$ in \eqref{eq:original}.

\begin{theorem}[Exact global count with a linear degree bound]
\label{thm:exact-degree}
Fix $k,m,\beta,c,\theta>0$, integers $N\ge1$, $K\ge2$, and distinct
numbers $0<h_1<\cdots<h_N$. Put
\begin{equation}\label{eq:degree-bound}
 D=2N+2\left\lceil\frac K2\right\rceil+2
 =\begin{cases}2N+K+2,&K\text{ even},\\
                 2N+K+3,&K\text{ odd},\end{cases}
\end{equation}
and assume $c>\theta m(\mathsf H_D-1)$, where
$\mathsf H_D=\sum_{n=1}^D1/n$. There exist $\alpha_0>0$, $b>a$,
$\rho_0>0$, and an explicitly defined family of real polynomials
$\widehat P_\rho$, $0<\rho<\rho_0$, such that
\begin{gather*}
 \deg\widehat P_\rho=D,\qquad
 \widehat P_\rho''(x)<0\quad(x\ge0),\qquad
 j_a^K\widehat P_\rho=j_a^KC_\theta,\\
 \widehat P_\rho(0)=\alpha_0,\qquad \widehat P_\rho(b)=0.
\end{gather*}
The system \eqref{eq:original} with growth $\widehat P_\rho$ has
exactly $N$ positive periodic orbits, all hyperbolic. On the section
$v=0$, $s>0$ of \eqref{eq:energy-coordinate}, their coordinates satisfy
\[
 s_i(\rho)=\rho\sqrt{2h_i}+O(\rho^2).
\]
Their stabilities alternate, the outermost is attracting, and the
coexistence equilibrium is a stable weak focus for even $N$ and an
unstable weak focus for odd $N$.
\end{theorem}

The numbers $\alpha_0,b$ are determined by the chosen limiting
polynomial and then remain fixed throughout the family. For every
fixed $c>0$ and each $(N,K)$, one can satisfy the displayed height
condition by choosing $\theta>0$ sufficiently small. For a
preassigned center curvature, the same degree conclusion is subject
to that condition. The proof, including the exact endpoint correction
and exclusion of every additional periodic orbit, is given in
\cref{sec:explicit-polynomials}.

Two restrictions accompany this degree bound. First, when a prescribed
jet fixes the stability of a focus,
the total number of hyperbolic positive periodic orbits must be even
for a stable focus and odd for an unstable focus
(\cref{prop:parity}). The center jet in \cref{thm:exact-degree}
leaves that stability free at a higher order. Second, degree bounds
for arbitrary prescribed jets or for approximation of arbitrary
baselines depend on the sizes of those data.
\Cref{sec:degree} gives explicit lower bounds and a constructive
data-dependent upper bound. This is a sufficient degree bound for the chosen center jet.

The proof separates the local creation of cycles from their global
exclusion. In energy coordinates, the even part of the growth profile
defines a reversible center, and the odd part determines the leading
return displacement. Harmonic moments prescribe its simple zeros at a
shrinking scale. A Lyapunov function for the limiting polynomial forces
every possible cycle toward the equilibrium; return-map estimates then
exclude cycles at both smaller and larger relative amplitudes.

The second result treats arbitrary local growth profiles.
\begin{theorem}[Localized realization with preservation of the germ]
\label{thm:main-density}
Let $\alpha$ be an admissible single-peaked profile at $a$. For every
$N\ge1$ there are admissible profiles $\alpha_\rho$, $\rho\downarrow0$,
such that:
\begin{enumerate}[label=(\roman*)]
\item $\alpha_\rho=\alpha$ on a neighborhood of $a$ and outside an
interval of length $O(\rho)$ centered at $a$;
\item $\norm{\alpha_\rho-\alpha}_{C^2([0,\infty))}\to0$;
\item \eqref{eq:original} with $\alpha_\rho$ has at least $N$ distinct
hyperbolic positive limit cycles converging to $E_c$.
\end{enumerate}
The neighborhood on which the germs agree may depend on $\rho$.
If $\alpha$ is globally strictly concave, every $\alpha_\rho$ can be
chosen globally strictly concave. The values $\alpha(0)$, $\alpha(a)$,
the zero $x_1$, and the entire growth profile away from the shrinking
interval are unchanged.
\end{theorem}

The $C^2$ conclusion can be refined. In the energy coordinate introduced
in \cref{sec:normal-form}, let the first nonzero odd term of the growth
profile have degree $d$. Then $d\ge3$ is odd, and the construction
converges in $C^{d-1}$. A sufficiently small $C^d$ perturbation that fixes
the lower jet has no cycle in a fixed sufficiently small neighborhood of
the equilibrium. This sharp threshold is proved in
\cref{sec:localized,sec:threshold}.

Polynomial profiles can retain additional ecological data.
\begin{theorem}[Strictly concave polynomial realization]
\label{thm:main-polynomial}
Let $\alpha$ be an admissible globally strictly concave profile at $a$,
with positive zero $x_1$. Fix integers $N\ge1$ and $K\ge2$, a number
$R>x_1$, and $\varepsilon>0$. There is a real polynomial
$\widehat\alpha$ such that
\begin{gather*}
 \widehat\alpha''(x)<0\quad(x\ge0),\qquad
 j_a^K\widehat\alpha=j_a^K\alpha,\qquad
 \widehat\alpha(0)=\alpha(0),\qquad
 \widehat\alpha(x_1)=0,\\
 \norm{\widehat\alpha-\alpha}_{C^2([0,R])}<\varepsilon,
\end{gather*}
and \eqref{eq:original} has at least $N$ distinct hyperbolic positive
limit cycles. Its unique maximum is $a$, and its unique positive zero
is $x_1$.
\end{theorem}

The degree in this approximation theorem can increase with the jet,
the approximation tolerance, and the chosen hyperbolicity margins.
\Cref{sec:degree} quantifies this dependence. Its conclusion is an
at-least-$N$ statement for an arbitrary baseline. Exact global counts
at specified regular center energies are obtained by the dissipative
extension theorem in \cref{sec:exact-extension}, which also admits
polynomial approximation with its count preserved.

The local realization theorem has a smooth infinite counterpart.
\begin{theorem}[One profile with infinitely many cycles]
\label{thm:main-infinite}
For every fixed $k,m,\beta>0$ and $c>0$, there is an admissible globally
strictly concave $C^\infty$ profile $\alpha$, with maximum at $a$ and
$\alpha(a)=c$, for which \eqref{eq:original} has infinitely many distinct
nested hyperbolic limit cycles converging to $E_c$. All derivatives of
$\alpha$ at $a$ agree with those of
\[
 \alpha_{\mathrm{cen}}(x)
 =c-m\left(\frac xa-1-\log\frac xa\right).
\]
\end{theorem}

The explicit center yields an additional finite-dimensional theory.
For odd perturbations of degrees $2r+3,\ldots,2r+2N+3$, the cyclicity
of every compact regular subannulus is exactly $N$. The limiting
energies, and even the actual section coordinates and multiplicities,
can be prescribed. Finally, \cref{sec:responses} treats a fixed nonlinear
response $p$. Under the simple break-even hypothesis, the condition
$ap'(a)<2p(a)$ permits strictly concave per-capita realizations; a response with elasticity at least
two everywhere excludes cycles for every strictly concave positive
low-density growth profile.

\paragraph{Organization.}
\Cref{sec:normal-form,sec:global-dynamics} give the coordinate
reduction, uniform confinement, and the global parity law.
\Cref{sec:explicit-polynomials} proves \cref{thm:exact-degree}.
\Cref{sec:moments,sec:exact-extension} treat prescribed regular
amplitudes and exact global extension.
\Cref{sec:localized,sec:threshold,sec:global,sec:degree} develop
local density, interpolation, and quantitative degree estimates.
\Cref{sec:infinite,sec:responses,sec:computations} give smooth
infinite realization, fixed nonlinear responses, and reproducible
computations.

\section{Energy coordinates and an explicit center}
\label{sec:normal-form}

\subsection{Basic geometry and periodic averages}

The positive quadrant is invariant. For an admissible profile, every
positive solution is bounded forward in time: $x(t)$ is bounded above
by $\max\{x(0),x_1\}$, and $z=kx+y$ satisfies
\[
 \dot z=kx\alpha(x)-my
       =kx(\alpha(x)+m)-mz\le C-mz
\]
for a constant $C$ on this bounded prey interval. The Jacobian at
$E_c=(a,c/\beta)$ has trace $a\alpha'(a)$ and determinant $mc$.
In particular, at a growth maximum located at $a$, its eigenvalues
are $\pm i\sqrt{mc}$.

\begin{proposition}[Identities for periodic coexistence]
\label{prop:periodic-identities}
For any positive nonconstant periodic orbit of period $T$, write
$\langle u\rangle=T^{-1}\int_0^T u(t)\,dt$. Then
\[
 \langle x\rangle=a,\qquad
 \beta\langle y\rangle=\langle\alpha(x)\rangle,\qquad
 \log\mu=\int_0^T x(t)\alpha'(x(t))\,dt,
\]
where $\mu$ is its transverse Floquet multiplier. If $\alpha$ is
strictly concave, then
\[
 0<\beta\langle y\rangle<\alpha(a).
\]
More precisely, if $0<\kappa\le-\alpha''\le K$ on the prey
projection of the orbit, then
\[
 \frac\kappa2\langle(x-a)^2\rangle
 \le \alpha(a)-\beta\langle y\rangle
 \le\frac K2\langle(x-a)^2\rangle.
\]
\end{proposition}
\begin{proof}
Integrate the equations for $\log y$ and $\log x$ over one period.
In the divergence integral, these two identities cancel all terms
except $x\alpha'(x)$, proving the multiplier formula. Strict Jensen
inequality gives the strict average-growth bound: $x$ cannot be constant
on a nonconstant orbit, since the prey equation would then also force
$y$ to be constant. The two quantitative
inequalities follow by Taylor's theorem at $a$ and
$\langle x-a\rangle=0$. The prey projection contains $a$, by the first
identity, so both curvature bounds apply throughout each Taylor segment.
\end{proof}

These identities constrain the means and stabilities of all the cycles
constructed below, even when their number is arbitrarily large.

\subsection{Canonical reduction}

The following reduction is a specialization of the generalized Filippov
transformation \cite[\S3]{GasullGuillamon1995}. We include the calculation to
fix the time and energy conventions.

\begin{lemma}[Exact energy-coordinate reduction]\label{lem:reduction}
Suppose $\alpha(a)=c>0$. Define
\begin{equation}\label{eq:energy-coordinate}
 s(x)=\sgn(x-a)
 \sqrt{2m\left(\frac xa-1-\log\frac xa\right)},
 \qquad v=\log\frac{\beta y}{c}.
\end{equation}
Then $s$ is a smooth increasing diffeomorphism from $(0,\infty)$
onto $\R$, with
$s(a)=0$ and $s'(a)=\sqrt m/a$. The positive time change
\[
 \frac{d\tau}{dt}=xs'(x)
 =\frac{m(x/a-1)}{s(x)}
\]
transforms \eqref{eq:original} into
\begin{equation}\label{eq:canonical}
 s'=f(s)-c(e^v-1),\qquad v'=s,
 \qquad f(s)=\alpha(x(s))-c.
\end{equation}
The time factor extends at $x=a$ to $\sqrt m$.
\end{lemma}
\begin{proof}
The expression inside the square root has a double zero at $a$ with
positive quadratic coefficient. The signed square root is therefore
smooth there. Differentiation gives $sxs'(x)=m(x/a-1)$. Both factors
$s$ and $x/a-1$ have the same sign. Finally,
\[
 \dot s=xs'(x)(\alpha(x)-ce^v),\qquad
 \dot v=m(x/a-1)=xs'(x)s,
\]
which proves the transformed equations. Since $s(x)\to-\infty$
as $x\downarrow0$ and $s(x)\to+\infty$ as $x\to\infty$,
the transformation is global on the positive quadrant.
\end{proof}

At a nondegenerate maximum of $\alpha$,
\[
 f(0)=f'(0)=0,\qquad f''(0)=\frac{a^2}{m}\alpha''(a)<0.
\]
Write $f=E+O$ for its even and odd parts.

\begin{lemma}[Even-part first integral]\label{lem:even-integral}
For every smooth even $E$ with $E(0)=0$, the field
$s'=E(s)-c(e^v-1)$, $v'=s$ has a nondegenerate center at the origin.
There is a smooth local function $H_E$ with a nondegenerate minimum
such that, for the full field \eqref{eq:canonical},
\begin{equation}\label{eq:odd-Lyapunov}
 \frac{dH_E}{d\tau}=K_w(s^2/2,v)\,sO(s),\qquad K_w>0.
\end{equation}
\end{lemma}
\begin{proof}
Put $w=s^2/2$ and write $E(s)=\mathcal E(w)$ for $w\ge0$.
The smooth function $\mathcal E$ has a smooth extension across zero.
Consider the scalar nonautonomous equation
\[
 \frac{dw}{dv}=\mathcal E(w)-c(e^v-1).
\]
Let $K(w,v)$ be the value at $v=0$ of the solution through $(w,v)$.
Smooth dependence gives $K_w>0$, $K(w,0)=w$, and
\[
 K_v+[\mathcal E(w)-c(e^v-1)]K_w=0.
\]
Set $H_E(s,v)=K(s^2/2,v)$. Its quadratic part is
$(s^2+cv^2)/2$, so its sufficiently small positive levels are ovals.
For the even field it is a first integral; the vector field has no
other zero near the origin, hence these ovals are periodic.
For the full field, substitution into the displayed equation gives
\eqref{eq:odd-Lyapunov}.
\end{proof}

This is the local form of the paired-energy-branch center and
nonoscillation criteria in \cite[Theorems A and B]{GasullGuillamon1995}.
In particular, if
$O(s)=bs^d+o(s^d)$, where $d$ is odd and $b\ne0$, then $sO(s)$ has
one strict sign away from $s=0$ in a sufficiently small neighborhood.
There are no periodic orbits in that neighborhood. For analytic $f$,
the equilibrium is a center if and only if $f$ is even.

For the explicit profile
\begin{equation}\label{eq:center-profile}
 \alpha_{\mathrm{cen}}(x)
 =c-\frac12s(x)^2
 =c-m\left(\frac xa-1-\log\frac xa\right),
\end{equation}
one has
\[
 \alpha_{\mathrm{cen}}'(a)=0,\qquad
 \alpha_{\mathrm{cen}}''(x)=-\frac{m}{x^2}<0.
\]
Its canonical system has the first integral
\begin{equation}\label{eq:center-integral}
 H_c(s,v)=\frac12e^v s^2+\frac c2(e^v-1)^2.
\end{equation}
Indeed, differentiating \eqref{eq:center-integral} along
$s'=-c(e^v-1)-s^2/2$, $v'=s$, gives zero.
The profile \eqref{eq:center-profile} is used locally; global smooth
strictly concave profiles agreeing with it near $a$ are constructed in
\cref{sec:global}.

For the explicit moment calculations we set $c=1$. The general case
reduces to this normalization by $s=\sqrt c\,u$ and the time change
$d\sigma=\sqrt c\,d\tau$. All amplitude statements in \cref{sec:moments}
use the normalized energy.

\section{Global confinement, return maps, and parity}
\label{sec:global-dynamics}

Throughout this section, $k,m,\beta>0$ are fixed,
$a=m/(k\beta)$, and $\alpha$ is an admissible profile with its
maximum at $a$. Write $c=\alpha(a)$, $\alpha_0=\alpha(0)>0$, and
let $x_1>a$ be its positive zero. The results below use the
single-peak assumptions; global strict concavity is not required.

\subsection{A common compact set for all periodic orbits}

\begin{lemma}[Uniform periodic-orbit bounds]
\label{lem:cycle-compactness}
Consider a family of admissible profiles satisfying
\[
 \alpha(0)\ge d_0>0,\qquad
 \alpha(a)\le c_1,\qquad x_1\le B.
\]
Every positive nonconstant periodic orbit of every member of this
family is contained in
\begin{equation}\label{eq:cycle-rectangle}
 Q=[\ell,B]\times[y_*,M],\qquad
 M=\frac{kB(c_1+m)}m,
 \quad \ell=\frac a2\exp\!\left(-\frac{2\beta M}m\right),
 \quad y_* =\frac{d_0}{2\beta}
       \left(\frac{\ell}{a}\right)^{2m/d_0}.
\end{equation}
In particular, no sequence of such periodic orbits can approach
either coordinate axis or escape to infinity.
\end{lemma}

\begin{proof}
At a largest prey coordinate on a periodic orbit,
$\alpha(x)=\beta y>0$, whence $x<x_1\le B$.
For $z=kx+y$ the equations give
\[
 \dot z=kx(\alpha(x)+m)-mz
       \le kB(c_1+m)-mz.
\]
At a maximum of $z$ on the orbit this implies $z\le M$, and hence
$y\le M$.

The identity $\langle x\rangle=a$ from
\cref{prop:periodic-identities} shows that a nonconstant periodic
orbit has points on both sides of $x=a$. Every excursion into
$x<a/2$ therefore begins at $x=a/2$. During this excursion,
\[
 \dot y\le-\frac m2y,
 \qquad \frac{d}{dt}\log x=\alpha(x)-\beta y\ge-\beta y.
\]
The integral of $y$ over any part of the excursion is at most
$2M/m$. Thus $x\ge\ell$.

Put $y_0=d_0/(2\beta)$. At a minimum of $x$, which is less than
$a$, one has $y=\alpha(x)/\beta\ge d_0/\beta=2y_0$.
Consequently, if the orbit reaches $y<y_0$, that excursion starts
with a downward crossing of $y=y_0$, at which $x<a$.
As long as $y<y_0$ and $x<a$,
\[
 \dot x\ge\frac{d_0}{2}x.
\]
The trajectory either exits this region or reaches $x=a$ within
time at most $T_0=2\log(a/\ell)/d_0$. Since $\dot y\ge-my$,
its predator coordinate during this interval is at least
$y_0e^{-mT_0}=y_*$. After an upward crossing of $x=a$, the prey
coordinate cannot cross back downward while $y<y_0$: at $x=a$
the prey vector field points strictly to the right. Moreover, $y$
increases while $x>a$. This proves the lower predator bound.
\end{proof}

The lemma needs only uniform bounds on three scalar quantities. In
particular, it applies both to families retaining the ecological
endpoint data exactly and to sufficiently small perturbations of
those data. For a fixed profile, one may take
$d_0=\alpha_0$, $c_1=c$, and $B=x_1$.

\begin{lemma}[Confinement by a limiting Lyapunov function]
\label{lem:lyapunov-confinement}
Let $X_n\to X_*$ in $C^1$ on a neighborhood of a compact set $Q$,
and let $\Gamma_n\subset Q$ be periodic orbits of $X_n$.
Suppose that a smooth function $H$ satisfies $X_*H\le0$ there.
Let $\mathcal I$ denote the largest compact invariant subset of
$\{X_*H=0\}\cap Q$.

If $H\le h_*$ on $\mathcal I$, every Hausdorff limit of the
$\Gamma_n$ is contained in $\{H\le h_*\}\cap Q$.
In particular, if $\mathcal I=\{E\}$ and $H$ has its unique
minimum on $Q$ at $E$, then $\Gamma_n\to\{E\}$ in Hausdorff
distance.
\end{lemma}

\begin{proof}
Take a subsequence converging in Hausdorff distance to a nonempty
compact set $L\subset Q$. Continuous dependence of solutions, or
equivalently compactness of the solutions through points of
$\Gamma_n$, shows that $L$ is invariant under $X_*$ in both time
directions. Choose $z\in L$ maximizing $H$. For $t\le0$,
monotonicity gives $H(\phi_t(z))\ge H(z)$, while maximality gives
the reverse inequality. The complete backward orbit through $z$
therefore lies in $\{X_*H=0\}\cap Q$, and $H$ is constant on it.
Its alpha-limit is a nonempty compact invariant subset of this
zero-dissipation set, hence is contained in $\mathcal I$.
It follows that $H(z)\le h_*$ and consequently $H\le h_*$ on $L$.
In the stated special case, $H(z)=H(E)$, so uniqueness of the
minimum forces $L=\{E\}$. The same argument applies to every
convergent subsequence.
\end{proof}

We will also use the following neighborhood formulation. Suppose
$X_*$ has a closed center disc $\mathcal D$ such that
$\mathcal I=\mathcal D$ and $H\le h_*$ on $\mathcal D$.
Within an admissible class having a common compact set
\eqref{eq:cycle-rectangle}, every open neighborhood of
$\{H\le h_*\}\cap Q$ contains all periodic orbits of every
sufficiently $C^1$-close field. Otherwise a sequence of excluded
periodic orbits would contradict
\cref{lem:lyapunov-confinement}. This is the form needed when a
local center is extended by a dissipative exterior.

\subsection{Persistence and a global transverse section}

\begin{lemma}[Interior persistence and a global return map]
\label{lem:global-return}
Every positive solution is eventually contained in a compact subset
of the positive quadrant. The half-line
\[
 \Sigma=\{(a,y):y>c/\beta\}
\]
has a smooth first-return map
$P:(c/\beta,\infty)\to(c/\beta,\infty)$ with $P'>0$.
Every positive periodic orbit meets $\Sigma$ exactly once, and
$P(y)<y$ for all sufficiently large $y$.
If $\alpha$ is real analytic on $(0,\infty)$, then $P$ is real
analytic on its whole domain.
\end{lemma}

\begin{proof}
We first prove the persistence assertion directly. Eventually
$x\le B_*:=x_1+a$: above this level the inequality
$\dot x\le x\alpha(x)$ forces a downward crossing, and the
level cannot be crossed upward. The preceding estimate for
$z=kx+y$ then implies that eventually
\[
 y\le M_*:=\frac{2kB_*(c+m)}m.
\]
Set $\ell_*=(a/2)\exp(-2\beta M_*/m)$.
A trajectory cannot remain in $x<a/2$ forever, since $y$ would
then decay exponentially, after which
$\dot x\ge\alpha_0x/2$ would force an exit. After a time at
which $x\ge a/2$ and $y\le M_*$, every subsequent excursion
into $x<a/2$ satisfies the same estimate as in
\cref{lem:cycle-compactness}. Thus eventually $x\ge\ell_*$.

Put $y_0=\alpha_0/(2\beta)$. A trajectory cannot remain in
$y<y_0$ forever either. Choose $b>a$ so close to $a$ that
$\alpha(b)>3\alpha_0/4$. While $x\le b$ and $y<y_0$,
monotonicity of $\alpha$ on either side of its maximum gives
$\dot x\ge\alpha_0x/4$. The trajectory reaches $x=b$, and
the vector field prevents a downward crossing of that level while
$y<y_0$. Thereafter
$\dot y\ge k\beta(b-a)y$, forcing an exit from $y<y_0$.
Once $x\ge\ell_*$ is established and the trajectory has reached
$y\ge y_0$, every subsequent downward excursion below $y_0$
satisfies the time-to-$a$ estimate in the preceding lemma.
Consequently, eventually
\[
 y\ge y_*^*:=\frac{\alpha_0}{2\beta}
             \left(\frac{\ell_*}{a}\right)^{2m/\alpha_0}>0.
\]
This proves interior persistence without an assumption on the
stability of the coexistence equilibrium.

Start now at a point of $\Sigma$. Since $\dot x<0$ there,
the trajectory enters $x<a$. If it never crossed $x=a$ again,
then $y$ would decrease to a positive limit. Its nonempty compact
omega-limit set would lie on a horizontal line. Invariance forces
$\dot y=0$ on that set, hence $x=a$, and then forces the set to
be the coexistence equilibrium $E_c=(a,c/\beta)$.
This is impossible for a trajectory remaining in one half-plane.
Indeed, in the canonical coordinates \eqref{eq:canonical}, with
$p=s$ and $q=\sqrt c\,v$, the polar angle satisfies
\[
 \frac{d}{d\tau}\arg(p+iq)=\sqrt c+O\bigl((p^2+q^2)^{1/2}\bigr).
\]
It is bounded away from zero near $E_c$, so a trajectory tending
to $E_c$ cannot remain on one side of $x=a$.

The first subsequent crossing of $x=a$ is therefore finite and
has $y<c/\beta$; equality would give the equilibrium, which a
nonconstant trajectory cannot reach in finite time. The trajectory
then enters $x>a$. The same argument, now with $y$ increasing,
gives a further finite crossing, necessarily on $\Sigma$.
All these crossings are transverse. Smooth dependence of the flow
and the implicit function theorem give a smooth first-return map.
Its derivative is positive; explicitly, the standard variational
formula expresses it as a positive exponential multiplied by the
ratio of the two negative transverse velocities. Analytic
dependence gives the analytic assertion when $\alpha$ is analytic.

Every positive periodic orbit surrounds $E_c$, by the planar index
formula, since there is no other equilibrium in the positive
quadrant. Along $\Sigma$ every crossing points to the left.
The intersections of an oriented Jordan curve with a ray transverse
to it alternate between entry and exit as one moves along the ray.
The ray from $E_c$ to infinity begins inside the curve and ends
outside it. Since all crossing orientations here agree, there is
exactly one intersection. Thus periodic orbits correspond precisely
to fixed points of $P$.

Finally, a trajectory starting at $(a,y)$ satisfies $x(t)<x_1$ for
$t>0$. With $M=kx_1(c+m)/m$, scalar comparison gives
\[
 z(t)\le M+(z(0)-M)e^{-mt}<z(0)
 \qquad\text{if }z(0)=ka+y>M.
\]
At the return to $\Sigma$ the prey coordinate is again $a$,
so $P(y)<y$ for every such initial value.
\end{proof}

\subsection{Parity and the analytic category}

\begin{proposition}[Parity of a finite hyperbolic cycle configuration]
\label{prop:parity}
Suppose the coexistence equilibrium is a focus and all positive
periodic orbits form a finite family of $N$ hyperbolic cycles.
When $N>0$, the cycles are nested, the outermost cycle is
attracting, and their stabilities alternate. Moreover,
\[
 E_c\text{ stable}\ \Longrightarrow\ N\text{ even},
 \qquad
 E_c\text{ unstable}\ \Longrightarrow\ N\text{ odd}.
\]
Here $N=0$ is allowed in the stable case. If the first nonzero
canonical odd coefficient is
$O(s)=bs^d+o(s^d)$, with $d$ odd, then $b<0$ gives the stable
case and $b>0$ the unstable case. A prescribed jet determining
this coefficient therefore determines the parity of any such
global configuration.
\end{proposition}

\begin{proof}
All cycles surround the unique equilibrium, so disjointness of
trajectories makes them nested. By \cref{lem:global-return},
$P(y)-y$ has precisely $N$ simple zeros and is negative for
large $y$. Its sign alternates at the zeros. The outermost zero
is therefore attracting, and the stabilities alternate inward.
Near $c/\beta$ the sign is negative for a stable focus and
positive for an unstable focus, proving the parity assertion.
The relation between $b$ and stability follows from
\cref{lem:even-integral}: $\dot H_E$ has the sign of $b$
away from $s=0$, and the only invariant subset of the local
zero-dissipation line is the equilibrium.
\end{proof}

The hypothesis concerns \emph{all positive periodic orbits}.
For a smooth growth rate, finiteness of the isolated limit cycles
alone does not exclude a separate period annulus. Such an annulus
would contribute an interval of fixed points to $P$ and invalidate
the simple-zero sign count. The constructions below exclude all
additional periodic orbits, so this distinction causes no ambiguity.

\begin{proposition}[No analytic center and finiteness of analytic cycles]
\label{prop:analytic-finite}
If an admissible profile is real analytic on $(0,\infty)$, its
coexistence equilibrium is a weak focus of finite order. It has
only finitely many positive periodic orbits, each isolated. In
particular, a globally strictly concave admissible polynomial
cannot possess a period annulus or infinitely many positive
limit cycles. If all its cycles are hyperbolic, their number
satisfies \cref{prop:parity}.
\end{proposition}

\begin{proof}
The signed energy coordinate is a real analytic diffeomorphism
from $(0,\infty)$ to $\mathbb R$, including across $x=a$.
Hence $f(s)=\alpha(x(s))-c$ is real analytic on $\mathbb R$.
If the equilibrium were a center, the analytic center criterion
following \cref{lem:even-integral} would make $f$ even near
zero. The identity theorem would then make it even on all of
$\mathbb R$. As $s\to-\infty$, one has $x(s)\to0$, and
therefore $f(s)\to\alpha_0-c$. Evenness would imply
$\alpha(x)\to\alpha_0>0$ as $x\to\infty$, contradicting
strict decrease beyond the positive zero $x_1$.

Thus the analytic odd part has a first nonzero term of some
finite odd degree $d\ge3$. By \cref{lem:even-integral}, the
small oval levels of the even-part first integral are one-sided
barriers. A periodic orbit can neither remain inside such an
oval nor enter and leave it. Consequently a neighborhood of
the equilibrium is met by no positive periodic orbit, and
the equilibrium is a stable or unstable weak focus.
The global return map in \cref{lem:global-return} is analytic
and is not the identity, since $P(y)<y$ for large $y$.
Its fixed points lie in a compact subinterval of
$(c/\beta,\infty)$: the upper bound follows from
\cref{lem:cycle-compactness}, and the lower separation from
$c/\beta$ follows from the local absence of periodic orbits.
An analytic function that is not identically zero has finitely
many zeros in such a compact interval. Every fixed point is
therefore isolated, and these are all the positive periodic
orbits.
\end{proof}

\subsection{Stability of an exact global cycle count}

\begin{proposition}[Exact-count stability under constrained perturbations]
\label{prop:exact-count-stability}
Let $\alpha_*$ be an admissible profile whose canonical odd part
has a first nonzero term
\[
 O_*(s)=b_*s^d+O(s^{d+2}),\qquad b_*\ne0,
\]
of finite odd degree $d\ge3$. Suppose that its positive periodic
orbits consist of exactly $N$ hyperbolic cycles, where $N\ge0$.
For every $R>x_{1,*}$, there exists $\epsilon>0$ such that
every admissible profile $\widetilde\alpha$ satisfying
\[
 j_a^{d-1}\widetilde\alpha=j_a^{d-1}\alpha_*,
 \qquad
 \|\widetilde\alpha-\alpha_*\|_{C^d([0,R])}<\epsilon
\]
also has exactly $N$ positive periodic orbits, all hyperbolic.
The endpoint values need not be retained exactly.
\end{proposition}

\begin{proof}
The fixed jet retains $c=\alpha_*(a)$ and hence the same
coexistence equilibrium and section $\Sigma$. For sufficiently
small $\epsilon$, one has
$\widetilde\alpha(0)\ge\alpha_*(0)/2$ and
$\widetilde\alpha(R)<0$. Admissibility then gives
$\widetilde x_1<R$. Thus \cref{lem:cycle-compactness}, with
$d_0=\alpha_*(0)/2$, $c_1=c$, and $B=R$, provides a common
compact rectangle for every periodic orbit under consideration.

Composition with the fixed analytic coordinate $x=x(s)$
preserves $C^d$ closeness on a small interval. The canonical
growth terms have identical jets through degree $d-1$, so
Taylor's theorem gives
\[
 |\widetilde O(s)-O_*(s)|
 \le\frac{\|\widetilde O-O_*\|_{C^d}}{d!}|s|^d.
\]
Consequently, on a fixed sufficiently small interval,
$s\widetilde O(s)$ has the sign of $b_*$ whenever $s\ne0$.
By \cref{lem:even-integral}, the corresponding even-part
first integrals have oval levels on a common neighborhood,
uniformly comparable to $(s^2+cv^2)/2$. This uniformity follows
from continuous dependence of the defining scalar equations
and the uniform $C^2$ bounds on the even parts. Their
derivatives along the full fields have the fixed sign of
$s\widetilde O(s)$. These ovals are one-sided barriers:
a periodic orbit can neither remain inside one nor enter and
leave it. Hence every nearby profile has a common neighborhood
of the equilibrium met by no positive periodic orbit.

The inner exclusion and the common compact rectangle put all
periodic-orbit intersections with $\Sigma$ in a fixed compact
interval $I\subset(c/\beta,\infty)$. The target return map
is defined on $I$ by \cref{lem:global-return}; its return
times are bounded and all crossings are transverse.
The relevant trajectories stay below their positive prey
zeros, hence in $x<R$. Smooth dependence therefore makes
the nearby return maps
$C^1$-close on $I$. The target displacement has precisely
$N$ simple zeros there. Each persists uniquely in a small
interval, while on the compact complement the displacement
is bounded away from zero. If $N=0$, this last observation
applies to all of $I$. Thus the complete count remains $N$,
and every surviving cycle remains hyperbolic.
\end{proof}

\section{Exactly prescribed global counts at an explicit degree}
\label{sec:explicit-polynomials}

This section gives a polynomial construction for which all positive
periodic orbits can be counted. The construction combines a Taylor
polynomial of even degree for a center profile with odd terms at a common shrinking
scale. For the limiting field, a Lyapunov function decreases strictly
off a line whose only invariant subset is the equilibrium. This
limit and the two extreme amplitude regimes exclude every
periodic orbit outside the prescribed scale.

\subsection{A family of centers and a concave Taylor polynomial}

Write $u=(x-a)/a$ and retain the energy coordinate $s$ in
\eqref{eq:energy-coordinate}. For $\theta>0$, define
\begin{equation}\label{eq:theta-center}
 C_\theta(x)=c-\theta m\bigl(u-\log(1+u)\bigr)
             =c-\frac\theta2s(x)^2,\qquad x>0.
\end{equation}
This local growth law is strictly concave, with
$C_\theta''(x)=-\theta m/x^2$. The associated canonical field has
the first integral
\begin{equation}\label{eq:theta-energy}
 H_\theta(s,v)=\frac12e^{\theta v}s^2+
 c\left[\frac{e^{(\theta+1)v}-1}{\theta+1}
       -\frac{e^{\theta v}-1}{\theta}\right].
\end{equation}
The second term has derivative $ce^{\theta v}(e^v-1)$ and its unique
minimum is zero at $v=0$. Thus $H_\theta\ge0$, with equality only at
$(0,0)$. For a general growth profile,
\begin{equation}\label{eq:theta-dissipation}
 H_\theta'=e^{\theta v}s\bigl[\alpha(x(s))-C_\theta(x(s))\bigr].
\end{equation}
These statements follow by direct differentiation. When $\theta=1$,
\eqref{eq:theta-energy} agrees with \eqref{eq:center-integral}.

Fix $N\ge1$ and $K\ge2$, and put
\begin{equation}\label{eq:degree-parameters}
 q=\left\lceil K/2\right\rceil,\qquad d=2q+1,\qquad
 D=d+2N+1=2(N+q+1).
\end{equation}
In particular, $D$ is even, $d>K$, and $D-2>K$. Let
$\mathsf H_D=\sum_{n=1}^D1/n$, and assume
\begin{equation}\label{eq:height-condition}
 c>\theta m(\mathsf H_D-1).
\end{equation}
The degree-$D$ Taylor polynomial of $C_\theta$ at $a$ is
\begin{equation}\label{eq:taylor-polynomial}
 A_D(x)=c+\theta m\sum_{n=2}^D\frac{(-1)^{n+1}}n u^n.
\end{equation}
It satisfies $A_D(a)=c$, $A_D'(a)=0$, and
$A_D(0)=c-\theta m(\mathsf H_D-1)>0$.

\begin{lemma}[Global concavity and a signed Taylor remainder]
\label{lem:even-taylor}
The polynomial $A_D$ is strictly concave on the entire real line.
For $u>-1$,
\begin{equation}\label{eq:signed-taylor-remainder}
 A_D(x)-C_\theta(x)
 =-\theta m\int_0^u\frac{t^D}{1+t}\,dt.
\end{equation}
The difference in \eqref{eq:signed-taylor-remainder} has sign opposite
to $u$ whenever $u\ne0$.
\end{lemma}
\begin{proof}
Differentiation gives
\[
 -A_D''(x)=\frac{\theta m}{a^2}S_D(u),\qquad
 S_D(u)=\sum_{j=0}^{D-2}(j+1)(-u)^j.
\]
For $u<0$ every summand is nonnegative and the constant term is
positive. For $u\ge0$, the finite geometric-sum identity gives
\begin{equation}\label{eq:taylor-curvature}
 S_D(u)=\frac{1+D u^{D-1}+(D-1)u^D}{(1+u)^2}>0.
\end{equation}
The derivative of $A_D-C_\theta$ with respect to $u$ is
$-\theta m u^D/(1+u)$. Its value at zero is zero, proving
\eqref{eq:signed-taylor-remainder}. Since $D$ is even and $1+t>0$
on the integration segment, the integral has the sign of $u$.
\end{proof}

\subsection{Moment interpolation and the polynomial formula}

For an analytic germ $G$ at $a$, denote its Taylor polynomial of
order $L$ by $T_{a,L}G$. Define
\begin{equation}\label{eq:Q-j}
 Q_j=T_{a,D-1}\bigl[s(x)^{d+2j}\bigr],\qquad 0\le j\le N.
\end{equation}
The polynomial $Q_j$ has degree at most $D-1$ and vanishes at $a$
to order $d+2j$. In particular,
\begin{equation}\label{eq:Q-top}
 Q_N=m^{(D-1)/2}u^{D-1}.
\end{equation}

Let $0<h_1<\cdots<h_N$ be any prescribed scaled energies. For the
harmonic oscillator $S'=-cV$, $V'=S$, direct parametrization gives
\begin{equation}\label{eq:explicit-harmonic-moments}
 \oint_{(S^2+cV^2)/2=h}S^{2j+1}\,dV
 =C_jh^{j+1},\qquad
 C_j=\frac{\pi}{\sqrt c\,2^j}\binom{2j+2}{j+1}.
\end{equation}
Choose $b_0,\ldots,b_N$ by the polynomial identity
\begin{equation}\label{eq:polynomial-target-M}
 M(h):=\sum_{j=0}^N b_jC_{q+j}h^{q+j+1}
 =-C_{q+N}h^{q+1}\prod_{i=1}^N(h-h_i).
\end{equation}
This gives explicit coefficients in terms of the elementary symmetric
functions of the $h_i$. The common factor $1/\sqrt c$ cancels, so
the $b_j$ do not depend on $c$. Moreover,
\begin{equation}\label{eq:b-signs}
 b_N=-1,\qquad \sgn b_0=(-1)^{N+1}.
\end{equation}

For a fixed small $\delta>0$, set
\begin{equation}\label{eq:raw-polynomial}
 P_\rho=A_D+\delta\sum_{j=0}^N b_j\rho^{2(N-j)}Q_j,
 \qquad 0\le\rho\le1.
\end{equation}
Its coefficientwise limit is
\begin{equation}\label{eq:limit-polynomial}
 P_0=A_D-\delta Q_N.
\end{equation}
To choose $\delta$ it suffices to compute the finite constants
\[
 L_0=\sum_{j=0}^N|b_j|\,|Q_j(0)|,\qquad
 L_2=\sum_{j=0}^N|b_j|
       \sup_{x\ge0}\frac{|Q_j''(x)|}{-A_D''(x)},
\]
and impose
\begin{equation}\label{eq:delta-choice}
 \delta L_0<\frac{c-\theta m(\mathsf H_D-1)}2,
 \qquad \delta L_2<\frac12.
\end{equation}
The suprema are finite: their denominators are positive, and their
numerators have smaller degree. They can also be bounded by
coefficient estimates or by the finite critical sets of rational
functions. It follows that, uniformly for $0\le\rho\le1$,
\[
 P_\rho(0)>0,\qquad -P_\rho''\ge-\tfrac12A_D''>0.
\]
Every $P_\rho$ has degree $D$, maximum $c$ at $a$, and a unique
positive zero to the right of $a$; its $K$-jet equals that of $C_\theta$.

\subsection{Fixing the endpoint data at the same degree}

Let $b>a$ be the positive zero of $P_0$, put $z=(b-a)/a>0$, and
write $E_\rho=P_\rho-P_0$. All coefficients of $E_\rho$ are
$O(\rho^2)$. Define the corrected family
\begin{equation}\label{eq:corrected-polynomial}
 \widehat P_\rho=P_\rho+t_0(\rho)u^{D-2}+t_1(\rho)u^{D-1},
\end{equation}
where
\begin{equation}\label{eq:endpoint-linear-system}
 \begin{pmatrix}1&-1\\z^{D-2}&z^{D-1}\end{pmatrix}
 \begin{pmatrix}t_0\\t_1\end{pmatrix}
 =-\begin{pmatrix}E_\rho(0)\\E_\rho(b)\end{pmatrix}.
\end{equation}
The determinant is $z^{D-2}(1+z)>0$, and the solution is
\begin{equation}\label{eq:endpoint-correction}
 t_1=\frac{E_\rho(0)-E_\rho(b)/z^{D-2}}{1+z},\qquad
 t_0=-\frac{zE_\rho(0)+E_\rho(b)/z^{D-2}}{1+z}.
\end{equation}
Thus $t_0,t_1=O(\rho^2)$, and, exactly,
\begin{equation}\label{eq:fixed-endpoint-data}
 \widehat P_\rho(0)=P_0(0),\qquad \widehat P_\rho(b)=0.
\end{equation}

The correction has degree at most $D-1$ and vanishes to order at least
$D-2>K$ at $a$. Hence it preserves both the degree and the required
jet. Each change from $P_0$ has coefficients $O(\rho^2)$ and degree
at most $D-1$. Its second derivative, divided by the strictly
positive polynomial $-P_0''$ of degree $D-2$, is uniformly small
on $[0,\infty)$. Consequently $\widehat P_\rho''<0$ globally for
all sufficiently small $\rho$. The fixed values in
\eqref{eq:fixed-endpoint-data} are the data of the chosen limiting
polynomial; they need not be specified independently in advance.

\subsection{A uniform return-map lemma}

The following elementary form of first-order averaging makes the
amplitude estimates precise. The even terms are retained in an exact
center before the odd perturbation is varied.

\begin{lemma}[Return maps near varying reversible centers]
\label{lem:uniform-return}
Consider fields
\[
 S'=B_\nu(S)-g_\nu(V)+\epsilon\Phi_\nu(S),\qquad V'=S,
\]
where $B_\nu$ is even, $B_\nu(0)=g_\nu(0)=0$,
$B_\nu\to0$, $g_\nu\to cV$, and $\Phi_\nu\to\Phi$ in $C^4$
on a fixed neighborhood of the compact annulus in question. For $\nu$
sufficiently small, the even field has a period annulus containing
any fixed compact harmonic annulus under consideration. On the
section $V=0$, $S>0$, use $h=S^2/2$. Its return displacement obeys
\begin{equation}\label{eq:uniform-return}
 \frac{\Delta(\nu,\epsilon,h)}\epsilon
 \longrightarrow \oint_{(S^2+cV^2)/2=h}\Phi(S)\,dV
\end{equation}
in $C^1$ on compact positive energy intervals as $(\nu,\epsilon)\to0$.
The assertion also holds along any sequence of the indicated fields
and amplitudes.
\end{lemma}
\begin{proof}
The scalar-flow construction in \cref{lem:even-integral}, with
$g_\nu(V)$ replacing $c(e^V-1)$, yields an exact first integral
$H_\nu$ normalized by $H_\nu(S,0)=S^2/2$. On the compact sets in
question it converges to $(S^2+cV^2)/2$. Alternatively, solutions
close to the harmonic ovals cross the fixed line $S=0$ twice, and
reversibility under $(S,V)\mapsto(-S,V)$ closes each orbit.
Continuous dependence and transversality give uniform bounds on
return times and their derivatives. The displacement is identically
zero at $\epsilon=0$. Its first derivative there is obtained by
integrating $K_w S\Phi_\nu(S)$ along an unperturbed oval, with
$K_w\to1$. This converges in $C^1$ to the right-hand side of
\eqref{eq:uniform-return}. Taylor's theorem in the independent
parameter $\epsilon$ gives a uniform $O(\epsilon^2)$ remainder.
The same estimates apply to sequences; no smooth joint parametrization
of competing amplitude ratios is required.
\end{proof}

\subsection{Exclusion at all amplitude scales}

\begin{proof}[Proof of \cref{thm:exact-degree}]
The construction \eqref{eq:corrected-polynomial} already proves the
degree, jet, concavity, and endpoint assertions. It remains to count
all its positive periodic orbits.

First, \eqref{eq:signed-taylor-remainder} and \eqref{eq:Q-top} imply
\[
 s\bigl[P_0(x(s))-C_\theta(x(s))\bigr]<0\qquad(s\ne0).
\]
Thus the derivative of \eqref{eq:theta-energy} along the limiting
field is strictly negative for $s\ne0$. The only invariant subset
of that line is the equilibrium: there $s'=-c(e^v-1)$ and $v'=0$.
The endpoint values, maximum, and positive zero of
$\widehat P_\rho$ are fixed, so \cref{lem:cycle-compactness} confines
every periodic orbit to one compact subset of the positive quadrant.
Since $\widehat P_\rho\to P_0$ smoothly there,
\cref{lem:lyapunov-confinement} shows that all possible periodic
orbits converge to $E_c$ as $\rho\downarrow0$.

Let $O_\rho$ be the odd part of
$\widehat P_\rho(x(s))-c$. On one fixed neighborhood of zero it has
the uniform analytic factorization
\begin{equation}\label{eq:odd-full-expansion}
 \begin{split}
 O_\rho(s)={}&\delta\sum_{j=0}^N
 b_j\rho^{2(N-j)}s^{d+2j}\\
 &+\rho^2s^{D-1}\mathcal A(s^2,\rho)
   +s^{D+1}\mathcal B(s^2,\rho),
 \end{split}
\end{equation}
where $\mathcal A,\mathcal B$ and all fixed finite derivatives are
bounded for small $s,\rho$. Indeed, the difference between $Q_j(x(s))$
and $s^{d+2j}$ starts at degree $D$. Since $D$ is even, its odd part
starts at degree $D+1$. The difference $A_D-C_\theta$ also starts
at degree $D+1$. Finally, $u(s)=s/\sqrt m+O(s^2)$ and the correction
coefficients are $O(\rho^2)$, so the odd part of the endpoint
correction starts at $\rho^2s^{D-1}$.

Every positive periodic orbit encloses the unique equilibrium and
meets the ray $v=0$, $s>0$ exactly once: the Jordan-ray argument of
\cref{lem:global-return} applies since $v'=s>0$ on this ray.
Let $r$ be that intersection
coordinate. The preceding confinement gives $r\to0$. We exclude
the two extreme ratios of $r$ and $\rho$.

\emph{Large relative amplitudes.}
Suppose a sequence of cycles has $r/\rho\to\infty$. Set
$s=rS$, $v=rV$; the initial point becomes $(1,0)$. Separate the
even part of the scaled field and use the independent odd amplitude
\[
 \epsilon=\delta r^{D-2}.
\]
By \eqref{eq:odd-full-expansion}, its normalized odd force converges
smoothly on compact sets to $b_NS^{D-1}$. The lower monomials have
factors $(\rho/r)^{2(N-j)}$; the two remainder terms are bounded
by constants times $\rho^2/\delta$ and $r^2/\delta$, respectively.
The even field converges to the harmonic oscillator. Applying
\cref{lem:uniform-return} at energy $1/2$, the displacement divided
by $\epsilon$ tends to
\[
 b_NC_{q+N}(1/2)^{q+N+1}\ne0.
\]
This contradicts periodicity.

\emph{Small relative amplitudes.}
Suppose instead that $r/\rho\to0$. Use the same spatial scaling but
take
\[
 \epsilon=\delta\rho^{2N}r^{d-1}.
\]
The normalized odd force now converges to $b_0S^d$. The higher
monomials carry factors $(r/\rho)^{2j}$, while the two errors are
bounded by
\[
 C\frac{\rho^2}{\delta}(r/\rho)^{2N},\qquad
 C\frac{r^2}{\delta}(r/\rho)^{2N}.
\]
They tend to zero. The normalized displacement tends to
$b_0C_q(1/2)^{q+1}\ne0$, again a contradiction.

Consequently there are constants $0<A<B<\infty$ such that every
cycle for every sufficiently small $\rho$ satisfies
\begin{equation}\label{eq:comparable-radii}
 A\rho\le r\le B\rho.
\end{equation}
For otherwise one could select a sequence contradicting one of the
two exclusions. The constants may be enlarged to include all
$\sqrt{2h_i}$ in their interior.

\emph{The prescribed scale.}
Scale $s=\rho S$, $v=\rho V$ and use
$\epsilon=\delta\rho^{D-2}$. The even field converges smoothly to
the harmonic oscillator, and the normalized odd force converges to
$\sum b_jS^{d+2j}$. Its return displacement satisfies
\begin{equation}\label{eq:scaled-displacement}
 \Delta(\rho,h)=\delta\rho^{D-2}\bigl[M(h)+O(\rho)\bigr]
 \quad\text{in }C^1([A^2/2,B^2/2]).
\end{equation}
The $O(\rho)$ estimate follows from analytic dependence of the
even field and odd remainders on $\rho$, with $\delta$ fixed.
The polynomial $M$ has exactly the $N$ simple positive zeros $h_i$.
In disjoint small intervals about them its derivative has fixed
nonzero sign; on the complementary compact set its absolute value
has a positive lower bound. Equation \eqref{eq:scaled-displacement}
therefore has exactly one simple zero in each of these intervals and
none elsewhere. By \eqref{eq:comparable-radii}, these exhaust all
positive periodic orbits.

The zeros satisfy $h_i(\rho)=h_i+O(\rho)$, hence
\begin{equation}\label{eq:explicit-cycle-asymptotics}
 \begin{split}
 s_i(\rho)&=\rho\sqrt{2h_i}+O(\rho^2),\\
 \mu_i(\rho)&=1+\delta\rho^{D-2}M'(h_i)+O(\rho^{D-1}).
 \end{split}
\end{equation}
Here $\mu_i$ is the nontrivial Floquet multiplier; coordinate and
positive time changes preserve it. From \eqref{eq:polynomial-target-M},
\[
 \sgn M'(h_i)=(-1)^{N-i+1}.
\]
Thus the outermost cycle is attracting and the stabilities alternate.
The first nonzero odd coefficient at the equilibrium is
$\delta b_0\rho^{2N}s^d$. Its sign is $(-1)^{N+1}$, so the
equilibrium is a stable weak focus for even $N$ and an unstable weak
focus for odd $N$, as also required by \cref{prop:parity}.
\end{proof}

\subsection{A degree-six example}

Take $a=m=1$, $c=3$, $\theta=1$, $N=1$, $K=2$, and $h_1=1$.
Then $D=6$, $d=3$, $b_0=5/3$, and $b_1=-1$. With $u=x-1$,
\[
 \begin{split}
 A_6&=3-\tfrac12u^2+\tfrac13u^3-\tfrac14u^4
          +\tfrac15u^5-\tfrac16u^6,\\
 Q_0&=u^3-u^4+\tfrac{11}{12}u^5,\qquad Q_1=u^5.
 \end{split}
\]
Choose $\delta>0$ by \eqref{eq:delta-choice}, and let $b=1+z>1$ be
the positive zero of $A_6-\delta u^5$. In this case
\eqref{eq:endpoint-correction} reduces to
\[
 t_0=\frac{5\delta\rho^2(2z-1)}{3z},\qquad
 t_1=-\frac{5\delta\rho^2(11z+12)}{36z}.
\]
The corrected polynomial has the particularly simple form
\[
 \widehat P_\rho=A_6-\delta u^5+
       \frac{5\delta}{3}\rho^2u^3(1+u)(1-u/z).
\]
It is globally strictly concave for small $\rho$, has
$\widehat P_\rho(0)=31/20+\delta$, positive zero $b$, and the
prescribed quadratic center jet. Its system has exactly one positive
periodic orbit, an attracting hyperbolic cycle with
$s(\rho)=\sqrt2\rho+O(\rho^2)$.

\begin{table}[t]
\centering
\caption{Degrees supplied by the explicit construction. Each row
retains the indicated center jet and gives exactly $N$ positive
periodic orbits, subject to \eqref{eq:height-condition}.}
\label{tab:degree-examples}
\begin{tabular}{rrrr}
\toprule
Number $N$ & Jet order $K$ & First free odd degree $d$ & Degree $D$\\
\midrule
1&2&3&6\\
2&2&3&8\\
3&2&3&10\\
4&2&3&12\\
3&4&5&12\\
3&5&7&14\\
\bottomrule
\end{tabular}
\end{table}

For a fixed $c,\theta$, condition \eqref{eq:height-condition} is a
sufficient condition for this Taylor construction at the stated
degree. For any fixed $c>0$ and each pair $(N,K)$, a sufficiently
small $\theta>0$ satisfies it. This latter choice changes the
preserved center curvature. The degree estimate is an existence
upper bound for this specified jet; \cref{sec:degree} quantifies
the additional costs of other interpolation and approximation data.

\section{Prescribed oscillations and constrained Abelian integrals}
\label{sec:moments}

Consider the local family
\begin{equation}\label{cyc:eq-family}
 s'=-\bigl(e^v-1\bigr)-\tfrac12s^2+F(s),\qquad v'=s,
 \qquad F(s)=\sum_{j=0}^{N}\lambda_j s^{2r+2j+3},
\end{equation}
where $r,N\ge0$ are integers. Put $q=e^v-1$ and $Y=q+s^2/2$.
Then the equations are exactly
\begin{equation}\label{cyc:eq-duffing}
 s'=-Y+F(s),\qquad Y'=s-\tfrac12s^3+sF(s).
\end{equation}
The unperturbed Hamiltonian is
\[
 K(s,Y)=\frac{Y^2}{2}+\frac{s^2}{2}-\frac{s^4}{8}.
\]
Its central period annulus is $0<K<1/2$. This is the truncated-pendulum
Hamiltonian. The original positive-predator condition is
$q=Y-s^2/2>-1$, which holds throughout this annulus. Indeed, on the oval
$K=h$ one has $q\in[-\sqrt{2h},\sqrt{2h}]$.

For $j\ge0$ define
\[
 J_j(h)=\oint_{K=h}s^{2j+3}\,dY
 =2\int_{-\sqrt{2h}}^{\sqrt{2h}}
 \left(\frac{2h-q^2}{1+q}\right)^{j+3/2}dq,
 \qquad 0<h<\frac12.
\]
The oval is oriented by the unperturbed flow, so $J_j>0$.

For completeness, the moments also admit the convergent representation
\begin{equation}\label{eq:hypergeom}
 J_j(h)=\pi c_jh^{j+2}
 {}_2F_1\!\left(\frac j2+\frac34,\frac j2+\frac54;j+3;2h\right),
 \qquad c_j=2^{-j-1}\binom{2j+4}{j+2}.
\end{equation}
Indeed, put $q=\sqrt{2h}\,t$ in the integral. Expanding
$(1+\sqrt{2h}\,t)^{-j-3/2}$ and integrating term by term removes the odd
terms; the beta integral gives the displayed hypergeometric series.
Consequently $J_j(h)=\pi c_jh^{j+2}(1+O(h))$, with analytic remainders.

Along the perturbed field, $K'=s(1+q)F(s)$. The first return displacement
is therefore $\oint F(s)\,dq=\oint F(s)\,dY$ to first order, since the
difference is the integral of the exact form $sF(s)\,ds$. We use the
usual Abelian-integral return-map principle, as in
\cite{GasullGuillamonLiZhang1996}.

\begin{theorem}[A constrained consequence of the Gavrilov--Iliev theorem]\label{cyc:thm-ect}
For every pair of integers $r,N\ge0$, the ordered family
$(J_r,J_{r+1},\ldots,J_{r+N})$ is an extended complete Chebyshev system on
$(0,1/2)$. More strongly, a nonzero real linear combination of these functions
has at most $N$ zeros, counted with multiplicity, in
$\mathbb C\setminus([1/2,\infty)\cup\{0\})$.
\end{theorem}

\begin{proof}
Set $s=2x$, $Y=2y$, and $e=h/2$. The rescaled Hamiltonian is
$H(x,y)=y^2+x^2-x^4$. For its central ovals, define
\[
 B_k(e)=-\oint_{H=e}x^{2k}y\,dx,
\]
using the counterclockwise orientation. Thus $B_k>0$ on $(0,1/4)$ and
\begin{equation}\label{cyc:eq-rescaling}
 J_j(h)=(2j+3)2^{2j+4}B_{j+1}(h/2).
\end{equation}
Integration of $d(x^{2k+1}y^3)$ along an oval yields the recurrence
\begin{equation}\label{cyc:eq-recurrence}
 (2k+7)B_{k+2}=(2k+4)B_{k+1}-(2k+1)eB_k,
 \qquad k\ge0.
\end{equation}
Moreover, direct differentiation gives the Picard--Fuchs system
\begin{equation}\label{cyc:eq-pf}
 \begin{pmatrix}B_0\\ B_1\end{pmatrix}
 =A(e)\begin{pmatrix}B_0'\\ B_1'\end{pmatrix},
 \qquad
 A(e)=\begin{pmatrix}
 4e/3&-2/3\\
 2e/15&4e/5-4/15
 \end{pmatrix}.
\end{equation}
Here
\[
 \det A(e)=\frac{4e(4e-1)}{15},\qquad
 \operatorname{tr}A(e)=(\det A(e))',
\]
and the eigenvalues of $A'$ are $4/3$ and $4/5$.

We apply Theorem~1 and Proposition~4 of Gavrilov and Iliev
\cite{GavrilovIliev2003}.
Their parameters are $\lambda=3/4$, $\mu=5/4$, and $\lambda^*=3/4$.
For $\sigma\ge3/4$, let
\[
 \begin{aligned}
 \mathcal V_\sigma=\bigl\{I(e)&=P(e)B_0(e)+Q(e)B_1(e):\ P,Q\in\mathbb R[e],\\
 &I(e)=O(|e|^\sigma)\text{ sectorially at infinity}\bigr\}.
 \end{aligned}
\]
Their theorem gives at most $\dim\mathcal V_\sigma$ zeros, counted with
multiplicity, in $D=\mathbb C\setminus[1/4,\infty)$ for every nonzero
element of this space. Their dimension formula is
\[
 \dim\mathcal V_\sigma=
 \lfloor\sigma-3/4\rfloor+\lfloor\sigma-5/4\rfloor+2.
\]
All hypotheses are displayed in \eqref{cyc:eq-pf}: there are two distinct
finite singular values $0,1/4$, and the oval integrals are analytic at $0$.

For $L\ge0$, put $\sigma_L=(2L+3)/4$. The Fuchsian exponents at infinity
give $B_0=O(|e|^{3/4})$ and $B_1=O(|e|^{5/4})$. Recurrence
\eqref{cyc:eq-recurrence} therefore implies
$B_k=O(|e|^{(2k+3)/4})$. Consequently
\[
 \operatorname{span}(B_0,\ldots,B_L)\subset\mathcal V_{\sigma_L}.
\]
Since $B_k(e)=b_ke^{k+1}(1+O(e))$ with $b_k>0$, these $L+1$ functions
are linearly independent. The displayed dimension formula gives
$\dim\mathcal V_{\sigma_L}=L+1$, so the inclusion is equality.

Now take $L=r+N+1$. A linear combination of
$B_{r+1},\ldots,B_{r+N+1}$ is an element of
$\mathcal V_{\sigma_L}$ and vanishes to order at least $r+2$ at $e=0$.
The complex zero bound is $L+1=r+N+2$, leaving at most $N$ zeros away
from the origin. Rescaling by \eqref{cyc:eq-rescaling} proves the stronger
assertion. Applying the same argument to every prefix proves the ECT
property.
\end{proof}

\paragraph{Elementary local alternative.}
The global theorem uses the cited complex nonoscillation result. A fully
elementary local statement follows from
\[
 J_j(h)=\pi c_jh^{j+2}(1+O(h)),\qquad
 c_j=2^{-j-1}\binom{2j+4}{j+2}.
\]
For $0\le\ell\le N$,
\[
 W(J_r,\ldots,J_{r+\ell})(h)=
 \left(\prod_{j=0}^{\ell}\pi c_{r+j}\right)
 \left(\prod_{j=1}^{\ell}j!\right)
 h^{(\ell+1)(r+2)}(1+O(h)).
\]
Thus all Wronskians are positive on a sufficiently short positive interval.
This alternative is useful when only local analyticity of a more general
restoring force is available.

\begin{corollary}[Interpolation of oscillation amplitudes]\label{cyc:cor-interpolation}
Fix $r,N\ge0$ and distinct energies
$0<h_1<\cdots<h_N<1/2$. There is a unique, up to a nonzero common
factor, polynomial $P(z)=\sum_{j=0}^N b_jz^j$ such that
\[
 M(h)=\sum_{j=0}^N b_jJ_{r+j}(h)
\]
vanishes at all the $h_i$. These are exactly its zeros on $(0,1/2)$, and
all are simple. One may replace the $N$ simple-zero conditions by Hermite
conditions at finitely many distinct energies with total multiplicity $N$;
the conclusion then holds with the prescribed multiplicities.
\end{corollary}

\begin{proof}
The homogeneous interpolation system has a nonzero solution. The ECT
property bounds its total number of zeros by $N$, which proves simplicity
in the first case and exact multiplicity in the second. The interpolation
matrix has rank $N$: otherwise the first $N$ basis functions would admit a
nonzero combination satisfying $N$ zero conditions, contradicting their
ECT property. Hence its kernel is one-dimensional. The last coefficient
$b_N$ is nonzero for the same reason.
\end{proof}

\begin{theorem}[Sharp compact-annulus cyclicity]\label{cyc:thm-cyclicity}
For each $r,N\ge0$, the $(N+1)$-parameter family
\eqref{cyc:eq-family} has cyclicity exactly $N$ on every nondegenerate
compact subannulus $h_-\le K\le h_+$ with
$0<h_-<h_+<1/2$. Here cyclicity counts cycles bifurcating from the regular
ovals of that compact subannulus as $\lambda\to0$.
The $N$ limiting energies may be prescribed arbitrarily in $(h_-,h_+)$.
The resulting hyperbolic cycles have alternating stability, with either
choice of the first stability type.
\end{theorem}

\begin{proof}
The return displacement on a fixed transversal is analytic in energy and
parameters and has the uniform expansion
\[
 \Delta(h,\lambda)=\sum_{j=0}^N\lambda_jJ_{r+j}(h)+O(\|\lambda\|^2)
\]
in every finite differentiability norm on a slightly larger compact
energy interval. If an upper bound $N$ failed for parameters tending to
zero, normalize by $\|\lambda\|$ and take a convergent subsequence of
directions on the unit sphere. The normalized displacements converge to
a nonzero combination of the $J_{r+j}$. Generalized Rolle's theorem (or
the local analytic zero theorem) shows that $N+1$ converging zeros, with
coalescing zeros counted with their limiting multiplicities, would give
at least $N+1$ zeros for this limiting combination. Theorem
\ref{cyc:thm-ect} excludes this. For the lower bound, use
Corollary~\ref{cyc:cor-interpolation} and take
$\lambda=\varepsilon b$. Each simple Melnikov zero persists as a
hyperbolic fixed point. Derivatives of a real function at successive
simple zeros alternate in sign; replacing $b$ by $-b$ reverses all
stabilities.
\end{proof}

\paragraph{Exact transversal placement.}
The actual, perturbed section coordinates can also be fixed exactly.
Normalize the interpolating vector by $b_N=1$ and put
$\lambda_N=\varepsilon$, $\lambda_j=\varepsilon b_j(\varepsilon)$ for
$j<N$. The equations
$\Delta(h_i,\lambda)/\varepsilon=0$ have at $\varepsilon=0$ the
invertible Jacobian $(J_{r+j}(h_i))_{i=1,\ldots,N;,j=0,\ldots,N-1}$.
The implicit function theorem gives analytic coefficients
$b_j(\varepsilon)$ for which each $h_i$ is an exact fixed point of the
return map. The same argument with the Hermite evaluation matrix fixes
prescribed multiple cycles and their exact multiplicities: the first
derivative not constrained to vanish tends, after division by
$\varepsilon$, to the corresponding nonzero Melnikov derivative.
These claims
concern transversal coordinates; the perturbed closed curves themselves
are naturally deformations of the prescribed unperturbed ovals.

\paragraph{Finite-jet preservation.}
In the original prey coordinate, the perturbation is
\[
 \sum_{j=0}^N\lambda_js(x)^{2r+2j+3}.
\]
Since $s(a)=0$ and $s'(a)>0$,
all derivatives of the prey growth function through order $2r+2$ at
$a$ agree exactly with those of the fixed center profile
$1-s(x)^2/2$. In particular its value and negative second derivative
are fixed independently of the number of cycles. Taking $r$ large
preserves any prescribed finite jet of this center profile while
realizing arbitrarily many cycles at arbitrary energies in the
period annulus. The prescribed jet in this statement belongs to the fixed center
profile. \Cref{sec:localized} treats arbitrary nondegenerate maximum
profiles by localized smooth perturbations.

\begin{remark}
The cyclicity bound concerns regular ovals on a compact subannulus in
the specified finite-dimensional family. The boundary two-saddle
polycycle and the dynamics outside the globally extended local model
are separate bifurcation problems.
Prescribed positions throughout the whole annulus are a statement about
the local canonical family. A simultaneous globally concave realization
with $\alpha(0)>0$ uses sufficiently small ovals. For example, the
left tangent intercept of the center profile at $\ell<a$ is
$\alpha_{\mathrm{cen}}(\ell)-\ell\alpha_{\mathrm{cen}}'(\ell)
=c+m\log(\ell/a)$; a concave extension positive at zero cannot retain
a center interval whose left endpoint makes this intercept nonpositive.
\end{remark}

\section{Exact global realization at prescribed amplitudes}
\label{sec:exact-extension}

The moment interpolation of \cref{sec:moments} prescribes the
number and locations of zeros on a center annulus. To make this
a global count, we construct a strictly dissipative exterior,
then control both the equilibrium and the last center oval.
This construction also provides exact global polynomial
realizations through constrained approximation, without a
restriction on the prescribed center height $c>0$.

\subsection{A concave extension with a dissipative exterior}

Keep $k,m,\beta,c>0$ fixed and put
\[
 u(x)=\frac{s(x)}{\sqrt c}
 =\operatorname{sgn}(x-a)
  \sqrt{\frac{2m}{c}\left(\frac xa-1-\log\frac xa\right)}.
\]
After the positive time change $d\sigma=\sqrt c\,d\tau$,
the center profile \eqref{eq:center-profile} becomes
\[
 u'=-(e^v-1)-\frac12u^2,\qquad v'=u.
\]
Its normalized first integral is
\begin{equation}\label{eq:extension-energy}
 H(u,v)=\frac{H_c(\sqrt c\,u,v)}c
       =\frac12e^vu^2+\frac12(e^v-1)^2.
\end{equation}
Thus the energies below are exactly the normalized energies used
in \cref{sec:moments}.

\begin{lemma}[A strictly dissipative concave extension]
\label{lem:dissipative-extension}
For every sufficiently small $b>0$ there exists a globally
strictly concave admissible profile $\alpha_b$ such that
\[
 \alpha_b(x)=\alpha_{\mathrm{cen}}(x)
       \quad\text{when }|u(x)|\le b,
\]
and
\begin{equation}\label{eq:extension-order}
 \alpha_b(x)>\alpha_{\mathrm{cen}}(x)\quad(u(x)<-b),
 \qquad
 \alpha_b(x)<\alpha_{\mathrm{cen}}(x)\quad(u(x)>b).
\end{equation}
It has its maximum $c$ at $a$ and satisfies $\alpha_b(0)>0$.
If $0<b<\sqrt2$, its positive periodic orbits are precisely the
center ovals
\[
 0<H\le h_b,\qquad h_b=\frac{b^2}{2}-\frac{b^4}{8}.
\]
The largest compact invariant subset of its zero-dissipation set
for $H$ is the closed center disc $\mathcal D_b=\{H\le h_b\}$.
\end{lemma}

\begin{proof}
Let $L<a<R$ be defined by $u(L)=-b$ and $u(R)=b$.
Choose a smooth function $w:[0,\infty)\to(0,\infty)$ with
\[
 w(x)=\frac m{x^2}\quad(L\le x\le R),
 \qquad
 0<w(x)<\frac m{x^2}\quad(0<x<L),
 \qquad
 w(x)>\frac m{x^2}\quad(x>R).
\]
It can be chosen small and constant near zero, and positive and
constant for all sufficiently large $x$. Smooth flat transitions
at $L$ and $R$ give the stated strict inequalities off the
matching interval. On the left, first take $b$ small enough that
$\int_L^a m/x\,dx<c$, and then make the transition interval
and the remaining curvature sufficiently small that
\[
 \int_0^a xw(x)\,dx<c.
\]
Define
\begin{equation}\label{eq:extension-curvature}
 \alpha_b(x)=c-\int_a^x(x-t)w(t)\,dt.
\end{equation}
Then $\alpha_b''=-w<0$, $\alpha_b'(a)=0$, and
$\alpha_b(a)=c$. The last integral inequality gives
$\alpha_b(0)>0$. Its positive right-hand zero exists and is
unique because the profile is strictly concave. Twice integrating
the curvature comparisons from $a$ proves both exact matching
on $[L,R]$ and \eqref{eq:extension-order}.

In the normalized coordinates, differentiation of
\eqref{eq:extension-energy} gives
\begin{equation}\label{eq:extension-Lyapunov}
 H'=e^vu\,\frac{\alpha_b(x(u))-\alpha_{\mathrm{cen}}(x(u))}{c}
 \le0,
\end{equation}
with strict inequality whenever $|u|>b$.
Every periodic orbit must therefore remain in the strip
$|u|\le b$, where the field agrees exactly with the center.

To identify the compact invariant part of that strip, put
$q=e^v-1$ and $p=e^{v/2}u$. Then
\[
 H=\frac{p^2+q^2}{2},\qquad q>-1,
 \qquad
 (p',q')=\sqrt{1+q}\,(-q,p).
\]
The center ovals $0<H<1/2$ are complete circles in these
coordinates. Levels $H\ge1/2$ meet the excluded line $q=-1$
in their closure, and no nonconstant trajectory on such a level
can remain in a compact subset of the $(u,v)$-plane in both
time directions. On the oval of energy $h<1/2$,
\[
 \max u^2=2\bigl(1-\sqrt{1-2h}\bigr).
\]
The oval remains in $|u|\le b$ exactly when $h\le h_b$.
The equilibrium and these ovals consequently form the entire
compact invariant part of the zero-dissipation strip.
\end{proof}

The ecological values $\alpha_b(0)$ and $x_{1,b}$ produced by
this extension are fixed once the curvature $w$ is chosen. The
next theorem preserves both values throughout its perturbation
family; it does not assert that two arbitrary external endpoint
values can be imposed independently of the chosen extension.

\subsection{Counting every positive periodic orbit}

\begin{theorem}[Exact global realization by a dissipative extension]
\label{thm:exact-extension}
Fix $N\ge1$, an odd integer $d=2r+3\ge3$, and an extension
$\alpha_b$ from \cref{lem:dissipative-extension}. For any
distinct energies
\[
 0<h_1<\cdots<h_N<h_b
\]
there is a smooth one-parameter family
$\alpha_\varepsilon$, $0<\varepsilon<\varepsilon_0$, of
globally strictly concave admissible profiles whose positive
periodic orbits consist of exactly $N$ hyperbolic cycles.
As $\varepsilon\to0^+$, these cycles converge to the
specified center ovals $H=h_i$. Moreover,
\[
 j_a^{d-1}\alpha_\varepsilon
   =j_a^{d-1}\alpha_{\mathrm{cen}},\qquad
 \alpha_\varepsilon(0)=\alpha_b(0),\qquad
 \alpha_\varepsilon(x_{1,b})=0.
\]
In particular, the maximum remains $c$ at $a$, and the positive
zero remains exactly $x_{1,b}$.
\end{theorem}

\begin{proof}
By \cref{cyc:cor-interpolation}, choose
\[
 F(u)=u^d P(u^2),\qquad P(z)=\sum_{j=0}^N b_jz^j,
\]
so that the first energy displacement of the center is
\[
 M(h)=\sum_{j=0}^N b_jJ_{r+j}(h)
\]
and has precisely the simple zeros $h_1,\ldots,h_N$ on
$(0,1/2)$. Normalize the common sign by $M(h_b)<0$.
Both $b_0$ and $b_N$ are nonzero. If either vanished, the
remaining $N$ consecutive moment functions would have a
nonzero linear combination with $N$ zeros, contrary to
\cref{cyc:thm-ect}.

Choose an even smooth cutoff $\chi(u)$ that equals one on a
neighborhood of $[-b,b]$ and whose compact support, expressed
in the prey coordinate, is contained in $(0,x_{1,b})$. Define
\begin{equation}\label{eq:extension-perturbation}
 \alpha_\varepsilon(x)=\alpha_b(x)
                  +c\varepsilon\chi(u(x))F(u(x)).
\end{equation}
Such a support is possible because the center profile is positive
at both endpoints of the matching interval when $b<\sqrt2$.
The perturbation is compactly supported away from zero and
$x_{1,b}$. Its $C^2$ norm is $O(\varepsilon)$, so the strictly
negative curvature on its support remains negative for small
$\varepsilon$. Outside that support the profile is unchanged.
The order $d$ of $F$ gives the required jet, and the support
gives the two exact endpoint values. Strict concavity then
preserves the unique maximum and positive zero.

We now exclude periodic orbits in four regions. This is necessary
because simple zeros of $M$ alone count only the nearby cycles.

\emph{The equilibrium region.}
Choose a small fixed $h_0>0$ such that $2h_0<h_1$ and
$uF(u)$ has one nonzero sign for $0<|u|$ on the disc
$H\le2h_0$. This is possible because $b_0\ne0$.
There the baseline is the exact center and $\chi=1$, so
\[
 H'=\varepsilon e^v uF(u).
\]
Its sign is fixed, with equality only on $u=0$. An orbit
cannot remain in that line unless it is the equilibrium.
The levels of $H$ therefore provide one-sided barriers:
a periodic orbit contained in this disc is impossible, and
one meeting $H\le h_0$ could not both enter and leave the
slightly larger disc. Hence no periodic orbit meets
$H\le h_0$.

\emph{The compact center annulus.}
Use the section $u=0,v>0$, with energy coordinate
$h=(e^v-1)^2/2$. On $h_0\le h\le h_b$, the unperturbed
first return is the identity, and smooth dependence gives
\begin{equation}\label{eq:extension-return-expansion}
 \Delta(h,\varepsilon)
 :=P_\varepsilon(h)-h
 =\varepsilon M(h)+O(\varepsilon^2)
 \quad\text{in }C^1.
\end{equation}
The variation formula is the one used in
\cref{sec:moments}; the cutoff is identically one on a
neighborhood of every unperturbed oval under consideration.
Around each simple zero $h_i$, the implicit function theorem
gives one and only one zero of $\Delta$ for small positive
$\varepsilon$. On the compact complement of these
neighborhoods, $M$ is bounded away from zero, so
\eqref{eq:extension-return-expansion} gives no other zeros.
There are exactly $N$ simple fixed points on this annulus.

\emph{A collar of the last center oval.}
The orbit $H=h_b$ is regular. Its return map extends smoothly
to a fixed collar $h_b\le h\le h_b+\zeta$, with
$h_b+\zeta<1/2$, and to small positive and negative
$\varepsilon$. For the baseline, the Lyapunov inequality
\eqref{eq:extension-Lyapunov} gives
$\Delta(h,0)\le0$ throughout this collar. At its inner
boundary,
\[
 \partial_\varepsilon\Delta(h_b,0)=M(h_b)<0.
\]
By continuity, after reducing $\zeta$ and the allowed amplitude,
$\partial_\varepsilon\Delta<0$ on the whole collar.
Thus $\Delta(h,\varepsilon)<0$ for every sufficiently small
positive $\varepsilon$ and every $h$ in the collar. There
are no periodic orbits with section coordinate there.

\emph{The remaining exterior.}
The profiles converge smoothly to $\alpha_b$ and retain
$\alpha_b(0)$, $c$, and $x_{1,b}$, so
\cref{lem:cycle-compactness} gives a common compact set for
all their periodic orbits. By
\cref{lem:dissipative-extension,lem:lyapunov-confinement},
every such periodic orbit lies in $\{H<h_b+\zeta\}$ for
sufficiently small $\varepsilon$. Otherwise a sequence of
exterior periodic orbits would have a Hausdorff limit whose
maximal energy exceeds the energy of the last center oval,
contradicting the confinement lemma. This excludes the
remaining exterior uniformly.

Finally, \cref{lem:global-return} shows that every positive
periodic orbit meets the upper section exactly once. The four
regions therefore exhaust all periodic orbits, and the $N$
simple return zeros already found are the complete list.
Simplicity makes every cycle hyperbolic, and their convergence
to $H=h_i$ follows from \eqref{eq:extension-return-expansion}.
\end{proof}

The sign normalization in this construction also fixes the local
stability. Since $M(h_b)<0$ and its $N$ zeros are simple,
its sign near zero is $(-1)^{N+1}$. The same is the sign of
$b_0$, because $J_r$ is the lowest-order positive moment.
Thus the equilibrium is stable for even $N$ and unstable for
odd $N$, precisely as required by \cref{prop:parity}. The
outermost cycle is always attracting.

\subsection{Polynomial transfer with no additional cycles}

\begin{corollary}[Exact global polynomial realization at fixed center data]
\label{cor:exact-polynomial-transfer}
Fix one sufficiently small nonzero $\varepsilon$ in
\cref{thm:exact-extension}, and let $d$ be the first nonzero
canonical odd degree of $\alpha_\varepsilon$.
For every $R>x_{1,b}$ and integers $J\ge d-1$, $L\ge d$,
there are globally strictly concave polynomials converging to
$\alpha_\varepsilon$ in $C^L([0,R])$ and satisfying exactly
\[
 j_a^J\alpha_n=j_a^J\alpha_\varepsilon,
 \qquad \alpha_n(0)=\alpha_b(0),
 \qquad \alpha_n(x_{1,b})=0,
\]
such that, for all sufficiently large $n$, their positive
periodic orbits consist of exactly $N$ hyperbolic cycles.
Consequently, for every finite jet of the specified center
profile \eqref{eq:center-profile}, with arbitrary fixed
$c>0$, an exact global polynomial realization exists.
This statement asserts finiteness of the required degree; the
explicit linear degree estimate is furnished separately by
\cref{thm:exact-degree} under its stated height condition.
\end{corollary}

\begin{proof}
Apply \cref{prop:polynomial-interpolation} with the stated
jet and endpoint constraints. The resulting polynomials are
globally strictly concave, have their maximum $c$ at $a$,
and have the same positive zero $x_{1,b}$.
They converge in $C^d$ because $L\ge d$, and retain the
jet through $d-1$ because $J\ge d-1$. The target profile
has exactly $N$ hyperbolic periodic orbits and a nonzero
canonical odd coefficient of degree $d$ by
\cref{thm:exact-extension}. All hypotheses of
\cref{prop:exact-count-stability} therefore hold, proving
that every sufficiently accurate polynomial approximant
has exactly $N$ positive periodic orbits, all hyperbolic.

To retain the jet of \eqref{eq:center-profile} through any
chosen finite order $K$, take
an odd $d>K$ in \cref{thm:exact-extension} and then choose
$J\ge d-1$. The construction works for every $c>0$ because
the matching interval of the smooth extension can be chosen
sufficiently small.
\end{proof}

The differentiability requirement in this transfer has a specific
purpose. Mere $C^1$ closeness preserves the already hyperbolic
cycles, but does not exclude new cycles approaching a degenerate
focus. The $C^d$ estimate together with the fixed lower jet
preserves the leading odd sign and supplies the missing local
barrier. The approximation retains the specified finite jet.

\section{Localized creation of cycles with preservation of the germ}
\label{sec:localized}

Consider the canonical system
\begin{equation}\label{eq:canonical-density}
 \dot s=f(s)-c(e^v-1),\qquad \dot v=s,\qquad c>0,
\end{equation}
where $f$ is smooth near zero and
\[
 f(0)=f'(0)=0,\qquad f''(0)<0.
\]
Write $f=E+O$, where $E$ is even and $O$ is odd. Suppose first that
\begin{equation}\label{eq:first-odd-term}
 O(s)=b s^d+O(s^{d+2}),\qquad b\ne0,\qquad d=2r+1\ge3.
\end{equation}

\begin{theorem}[Localized cycle creation]\label{thm:localized-density}
Let $N\ge1$ and let $0<h_1<\cdots<h_N$ be prescribed. There is an odd
function $R\in C_c^\infty(\mathbb R)$, vanishing on a neighborhood of zero,
such that, for all sufficiently small $\rho>0$, the function
\[
 f_\rho(s)=f(s)+\rho^dR(s/\rho)
\]
has the following properties.
\begin{enumerate}
\item $f_\rho=f$ both on a neighborhood of zero and outside an interval
      $|s|<B\rho$, where $B$ is independent of $\rho$.
\item $\|f_\rho-f\|_{C^{d-1}}=O(\rho)$, and $f_\rho'(s)$ has the sign of
      $-s$ throughout a fixed sufficiently small neighborhood of zero.
\item The system obtained by replacing $f$ with $f_\rho$ in
      \eqref{eq:canonical-density} has $N$ distinct hyperbolic limit cycles.
      On the section $v=0$, $s>0$, their intersection coordinates satisfy
      \[
       s_i(\rho)=\rho\sqrt{2h_i}+O(\rho^2).
      \]
\item Their multipliers have the form
      \[
       \mu_i(\rho)=1+\rho^{d-1}\bigl(M_0'(h_i)+O(\rho)\bigr),
      \]
      where $M_0'(h_i)\ne0$. The signs of these derivatives alternate;
      the first has sign $-\operatorname{sgn}(b)$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first construct $R$. For the harmonic oscillator
\[
 \dot S=-cV,\qquad \dot V=S,
\]
let $\gamma_h$ denote the oval $(S^2+cV^2)/2=h$. Its odd moments are
\begin{equation}\label{eq:harmonic-moments}
 \oint_{\gamma_h}S^{2j+1}\,dV=K_jh^{j+1},\qquad
 K_j=\frac{\pi}{\sqrt c\,2^j}\binom{2j+2}{j+1}>0.
\end{equation}
Choose a compact interval $I\Subset(0,\infty)$ containing all $h_i$ in its
interior. There are unique numbers $a_1^0,\ldots,a_N^0$ such that
\begin{equation}\label{eq:target-melnikov-polynomial}
 bK_rh^{r+1}+\sum_{\ell=1}^Na_\ell^0K_{r+\ell}h^{r+\ell+1}
 =bK_rh^{r+1}\prod_{i=1}^N(1-h/h_i).
\end{equation}
Take a smooth even cutoff $\chi$ that equals one on an interval containing
the $S$-projections of all $\gamma_h$, $h\in I$, and has compact support.
Take another smooth even cutoff $\theta_\kappa$ that vanishes for
$|S|\le\kappa$ and equals one for $|S|\ge2\kappa$.
The matrix
\[
 A_{i\ell}(\kappa)
 =\oint_{\gamma_{h_i}}
   \theta_\kappa(S)S^{2(r+\ell)+1}\,dV
\]
converges as $\kappa\downarrow0$ to
$K_{r+\ell}h_i^{r+\ell+1}$. The latter matrix is invertible: after
factoring positive row and column factors, it is a Vandermonde matrix.
Consequently, for all sufficiently small fixed $\kappa$, there are unique
$a_\ell(\kappa)$, converging to $a_\ell^0$, for which
\[
 M_0(h_i)=0,\qquad
 M_0(h):=\oint_{\gamma_h}
 \left[bS^d+\theta_\kappa(S)
       \sum_{\ell=1}^Na_\ell(\kappa)S^{2(r+\ell)+1}\right]dV.
\]
Moreover, $M_0$ and its first derivative converge uniformly on $I$ to
the right-hand side of \eqref{eq:target-melnikov-polynomial}. This follows
directly from the parametrization
\[
 S=\sqrt{2h}\cos\vartheta,\qquad
 V=\sqrt{2h/c}\sin\vartheta.
\]
The cutoff error is supported where $|S|\le2\kappa$; differentiation in
$h$ remains harmless because $h$ is bounded away from zero. In particular,
the prescribed zeros remain simple and retain the derivative signs in
\eqref{eq:target-melnikov-polynomial}. Fix such a $\kappa$ and put
\[
 R(S)=\chi(S)\theta_\kappa(S)
       \sum_{\ell=1}^Na_\ell(\kappa)S^{2(r+\ell)+1}.
\]

Now rescale $s=\rho S$, $v=\rho V$. The modified system becomes
\[
 \dot S=B_\rho(S,V)+\rho^{d-1}D_\rho(S),\qquad \dot V=S,
\]
where
\[
 B_\rho(S,V)=\frac{E(\rho S)}\rho
              -c\frac{e^{\rho V}-1}\rho,
 \qquad
 D_\rho(S)=\frac{O(\rho S)}{\rho^d}+R(S).
\]
Both expressions extend smoothly to $\rho=0$, with
\[
 B_0(S,V)=-cV,\qquad D_0(S)=bS^d+R(S).
\]
For every sufficiently small $\rho$, the unperturbed field
$(B_\rho,S)$ is reversible under $(S,V)\mapsto(-S,V)$ and has an elliptic
linearization at the origin. Its local orbits are periodic. One elementary
proof uses the two successive intersections of a near-harmonic orbit with
the fixed line $S=0$; reversibility closes the orbit. Equivalently, the
scalar-flow construction of $K$ in \cref{lem:even-integral}
gives a smooth first integral $H_\rho$ normalized by
$H_\rho(S,0)=S^2/2$; as $\rho\to0$ it converges smoothly on the required
compact set to $(S^2+cV^2)/2$. Consequently, on any fixed compact annulus
containing the ovals indexed by $I$, the periodic-orbit construction and
the transversality of the section are uniform in $\rho$.

Introduce an independent perturbation parameter $\epsilon$ and write
\[
 \dot S=B_\rho(S,V)+\epsilon D_\rho(S),\qquad \dot V=S.
\]
On the section $V=0$, $S>0$, use $h=S^2/2$. Its displacement is smooth
in $(\rho,\epsilon,h)$ and vanishes identically when $\epsilon=0$.
Uniformly in $C^1(I)$,
\[
 \Delta(\rho,\epsilon,h)
 =\epsilon\bigl(M_\rho(h)+O(\epsilon)\bigr),
 \qquad M_\rho=M_0+O(\rho).
\]
At $\rho=0$, the formula for $M_0$ follows by integrating the derivative
of $(S^2+cV^2)/2$ along $\gamma_h$. Substituting
$\epsilon=\rho^{d-1}$ gives
\[
 \rho^{1-d}\Delta(\rho,\rho^{d-1},h)=M_0(h)+O(\rho)
 \quad\hbox{in }C^1(I).
\]
The implicit function theorem yields one hyperbolic cycle near each
$h_i$, with $h_i(\rho)=h_i+O(\rho)$ and the stated multipliers.

Finally, for each $0\le j\le d-1$,
\[
 \left\|\frac{d^j}{ds^j}(f_\rho-f)\right\|_\infty
 \le \rho^{d-j}\|R^{(j)}\|_\infty.
\]
This proves the norm estimate. Because $R$ vanishes near zero,
$R'(S)/S$ is bounded, and
\[
 \frac{f_\rho'(s)-f'(s)}s
 =\rho^{d-2}\frac{R'(s/\rho)}{s/\rho}\longrightarrow0
\]
uniformly on the support. Since $f'(s)/s\to f''(0)<0$, the derivative
sign is preserved. All germ and support assertions are immediate.
\end{proof}

\begin{corollary}[Strictly concave prey growth]\label{cor:concave-density}
Fix $k,m,\beta>0$ and set $a=m/(k\beta)$. Let $\alpha$ be any admissible
smooth prey growth function with maximum at $a$ and $\alpha(a)>0$.
If its canonical odd part has a first nonzero term of degree $d$, then
for every $N$ there are growth functions $\alpha_\rho$ with at least $N$
hyperbolic positive limit cycles, equal to $\alpha$ near $a$ and outside
a shrinking neighborhood of $a$, and converging to $\alpha$ in
$C^{d-1}$. In particular, the carrying capacity, the value at zero, the
tail, and the entire germ at the maximum are unchanged.

If $\alpha''<0$ globally, the functions $\alpha_\rho$ may also be chosen
globally strictly concave. Hence profiles arbitrarily close in $C^2$ to
an admissible quadratic profile $\alpha(x)=c-b(x-a)^2$, $c>ba^2$,
can have arbitrarily many hyperbolic cycles.
\end{corollary}

\begin{proof}
Use the smooth local coordinate
$s(x)=\operatorname{sgn}(x-a)\sqrt{2m(x/a-1-\log(x/a))}$ and put
$f(s)=\alpha(x(s))-\alpha(a)$. Add
$\rho^dR(s(x)/\rho)$ to $\alpha$. The coordinate change preserves the
germ, support, and norm conclusions. Since $d\ge3$, the perturbation is
$C^2$-small. Strict concavity is preserved on its shrinking support,
where the original second derivative is bounded above by a negative
constant; outside the support the growth function is unchanged.
For the quadratic profile the first canonical odd term has degree three:
\[
 f(s)=-\frac{ba^2}{m}s^2
       -\frac{2ba^2}{3m^{3/2}}s^3+O(s^4).
\]
\end{proof}

\section{The sharp differentiability threshold}
\label{sec:threshold}

\begin{proposition}\label{prop:sharp-topology}
Under \eqref{eq:first-odd-term}, there are $s_0>0$, a neighborhood $U$ of the
origin, and $\epsilon_0>0$ such that every smooth $\widetilde f$ satisfying
\[
 j_0^{d-1}\widetilde f=j_0^{d-1}f,
 \qquad \|\widetilde f-f\|_{C^d([-s_0,s_0])}<\epsilon_0
\]
has no periodic orbit contained in $U$ for its canonical system.
Thus the $C^{d-1}$ approximation assertion cannot generally be upgraded
to $C^d$ while preserving the indicated jet.
\end{proposition}

\begin{proof}
Shrink the $s$-interval so that $O(s)/s^d$ has the sign of $b$ and
absolute value at least $|b|/2$. Taylor's theorem and the jet condition
give
\[
 |(\widetilde f-f)_{\rm odd}(s)|
 \le \frac{\|\widetilde f-f\|_{C^d}}{d!}|s|^d.
\]
For a sufficiently small norm bound, the odd part
$\widetilde O$ therefore has the sign of $bs$ for $s\ne0$.

Apply \cref{lem:even-integral} to the even part $\widetilde E$.
Its local function $H_{\widetilde E}$ satisfies
\[
 \dot H_{\widetilde E}=K_w\,s\widetilde O(s),\qquad K_w>0.
\]
This has the fixed sign of $b$ away from $s=0$, and its integral over a
nonconstant periodic orbit cannot vanish. The scalar flow defining $K$
exists on a common neighborhood under the stated small $C^d$ bound,
by continuous dependence and uniform $C^2$ bounds on the even part.
\end{proof}

\subsection{The flat odd-part case}

If $O$ is flat at zero, then for every finite $k$ and every $N$ one
can still create at least $N$ hyperbolic cycles while preserving the
entire germ and making $\|f_\rho-f\|_{C^k}\to0$.
Choose an odd integer $d=2r+1>\max\{k,2\}$ and use the same outer and
inner cutoffs. This time the leading monomial must also be inserted:
\[
 R_\kappa(S)=\chi(S)\theta_\kappa(S)
 \sum_{\ell=0}^N a_\ell(\kappa)S^{d+2\ell},
 \qquad a_0(\kappa)=1.
\]
Solve the $N$ equations
$\oint_{\gamma_{h_i}}R_\kappa(S)\,dV=0$ for
$a_1(\kappa),\ldots,a_N(\kappa)$. At $\kappa=0$ their coefficient
matrix is the invertible Vandermonde-type matrix used above, and the
target displacement is $K_rh^{r+1}\prod_i(1-h/h_i)$. For small fixed
$\kappa$ the coefficients converge, the prescribed zeros remain
simple, and their derivative signs are unchanged.

Now $O(\rho S)/\rho^d\to0$ smoothly on compact sets, including smooth
extension in $\rho$ at zero by flatness. The limiting displacement is
$\oint R_\kappa(S)\,dV$. The same two-parameter return-map proof gives
the cycles, and the norm estimate is $O(\rho^{d-k})$. Taking $k$
successively larger and choosing the corresponding scales sufficiently
small gives a sequence converging in the smooth Fr\'echet topology,
with any prescribed sequence of finite lower bounds on cycle counts.

\begin{proof}[Proof of \cref{thm:main-density}]
If the canonical odd part has a first nonzero Taylor coefficient,
\cref{thm:localized-density,cor:concave-density} apply, and $d\ge3$
gives $C^2$ convergence. If all its Taylor coefficients vanish, apply
the flat case with $k=2$. The perturbations vanish near the maximum and
outside their shrinking support; hence the low-density value, positive
zero, and the germ are exactly preserved. On the support, strict
concavity follows from $C^2$ convergence and the negative curvature of
the original profile near its maximum. Outside the support the profile
is unchanged.
\end{proof}

\begin{remark}
Germ preservation means that, for each member of the approximating
family, there is a neighborhood on which the functions agree. The size
of that neighborhood shrinks with the perturbation scale. In the
finite-order odd case, the family converges in $C^{d-1}$ and need not
converge in $C^d$. These are the topology and locality features used by
the realization theorem.
\end{remark}

\section{Global concavity and polynomial realization}
\label{sec:global}

Local oscillation constructions can be extended without changing the
vector field on the selected compact cycles. The following elementary
extension lemma will also be used for nonlinear responses.

\begin{lemma}[Concave extension]\label{lem:concave-extension}
Let a smooth local function $A$ be given near $a>0$, with
$A(a)>0$, $A''<0$ locally, and
\[
 L:=A(a)-aA'(a)>0.
\]
After restricting its local domain if necessary, it extends to a smooth
function on $[0,\infty)$ that is strictly concave, positive at zero,
has a unique nondegenerate maximum at a positive point, and has a unique
positive zero to the right of that maximum.
\end{lemma}

\begin{proof}
Write $A_0=A(a)$, $D=A'(a)$, and prescribe a global smooth weight
$w>0$ agreeing with $-A''$ on a small interval around $a$. Define
\[
 \widetilde A(x)=A_0+D(x-a)-\int_a^x(x-t)w(t)\,dt.
\]
Then $\widetilde A=A$ locally and $\widetilde A''=-w<0$. The two
conditions needed on the left extension are
\[
 \int_0^a t w(t)\,dt<L,
 \qquad D+\int_0^a w(t)\,dt>0.
\]
The first follows by restricting the prescribed interval about $a$ and
taking a sufficiently small positive background elsewhere. If $D<0$,
the second can be obtained by adding a positive bump of mass larger than
$-D$ close to zero. Its contribution to the first, weighted integral
can be made arbitrarily small by placing its support sufficiently close
to zero. Smooth positive interpolation at the ends of the prescribed
interval does not affect these strict inequalities. On the right choose
$w$ eventually to be a positive constant. Thus
$\widetilde A(0)>0$, $\widetilde A'(0)>0$,
$\widetilde A'(x)\to-\infty$, and $\widetilde A(x)\to-\infty$.
Strict concavity gives the unique nondegenerate maximum and the claimed
zero.
\end{proof}

Taking $A=\alpha_{\mathrm{cen}}$ from \eqref{eq:center-profile} gives
$A(a)-aA'(a)=c>0$. Thus there are admissible globally strictly concave
profiles that agree exactly with this integrable model on a sufficiently
small neighborhood of $a$.

\subsection{Polynomial approximation with exact constraints}
\begin{proposition}\label{prop:polynomial-interpolation}
Let $\alpha\in C^\infty([0,\infty))$ be strictly concave, with
$\alpha(a)=c>0$, $\alpha'(a)=0$, $\alpha(0)>0$, and
$\alpha(x_1)=0$ for $x_1>a$. Fix $R>x_1$, a finite jet order $K\ge2$, and a finite
approximation order $L$. Then $\alpha$ can be approximated on $[0,R]$
in $C^L$ by polynomials $\alpha_n$ satisfying, exactly,
\[
 \alpha_n''(x)<0\quad(x\ge0),\qquad
 j_a^K\alpha_n=j_a^K\alpha,\qquad
 \alpha_n(0)=\alpha(0),\qquad \alpha_n(x_1)=0.
\]
In particular, any finite collection of hyperbolic positive limit cycles
is preserved by a sufficiently accurate such approximation.
\end{proposition}

\begin{proof}
Put $w=-\alpha''>0$ on $[0,R]$, choose
$0<d<\min_{[0,R]}w$, and define $q=\sqrt{w-d}$. Polynomial
approximation with Hermite interpolation gives polynomials $p_n\to q$
in any prescribed finite differentiability norm, with
$j_a^{K-2}p_n=j_a^{K-2}q$. One elementary construction approximates a
sufficiently high derivative of $q$ uniformly and integrates repeatedly,
using the exact lower derivatives of $q$ at $a$ as integration constants.

Choose $2M>K-2$. Introduce
\[
 p_{n,t}(x)=p_n(x)
 \bigl[1+t_0(x-a)^{2M}+t_1(x-a)^{2M+1}\bigr],
 \qquad w_{n,t}=p_{n,t}^2+d.
\]
These weights are globally positive polynomials and retain the required
jet at $a$. The two equations to be imposed are
\[
 \int_0^a xw_{n,t}(x)\,dx=c-\alpha(0),\qquad
 \int_a^{x_1}(x_1-x)w_{n,t}(x)\,dx=c.
\]
At $t=0$, the Jacobian of the two left-hand sides has rows
$(A_-,B_-)$ and $(A_+,B_+)$, where
\[
 A_->0,\quad B_-<0,\qquad A_+>0,\quad B_+>0.
\]
Indeed, apart from positive weights, the entries are integrals of
$2p_n^2(x-a)^{2M}$ and $2p_n^2(x-a)^{2M+1}$ over the left and right
intervals, respectively. Thus the determinant is strictly positive.
View the two moments as a smooth map of $(p,t)$, with $p$ in a
neighborhood of $q$ in $C([0,R])$. At $(q,0)$ the target moments hold
and the displayed Jacobian is invertible. The implicit function theorem
with $p$ as a Banach-space parameter gives a continuous solution $t(p)$
near $q$, with $t(q)=0$. Hence $t_n=t(p_n)\to0$ solves both moment
equations exactly.

Define
\[
 \alpha_n(x)=c-\int_a^x(x-u)w_{n,t_n}(u)\,du.
\]
Then $\alpha_n''=-w_{n,t_n}<0$ globally,
$\alpha_n(a)=c$, and $\alpha_n'(a)=0$. The weight jet gives the full
requested growth-rate jet, and the two moment equations give the two
endpoint values. The differentiable approximation follows from the
construction. Every positive periodic orbit of the target system lies
in $0<x<x_1$, since at a maximum of $x$ along such an orbit one has
$\alpha(x)>0$. Thus $C^1$ approximation on this interval suffices for
the persistence of its finitely many hyperbolic cycles.
\end{proof}

\begin{proof}[Proof of \cref{thm:main-polynomial}]
First apply \cref{thm:main-density} to the prescribed profile, taking the
perturbation small enough that the resulting strictly concave profile
$\alpha_* $ is within $\varepsilon/2$ of $\alpha$ in $C^2([0,R])$.
It has $N$ hyperbolic cycles, agrees with $\alpha$ near $a$, and has the
same values at $0$ and $x_1$. Apply
\cref{prop:polynomial-interpolation} to $\alpha_*$, retaining the jet
through order $K$ and the two endpoint values. Choose the approximation
within $\varepsilon/2$ in $C^2$ and within the $C^1$ persistence
neighborhood of all $N$ cycles. The resulting polynomial has all the
asserted properties.
\end{proof}

\begin{corollary}[Fixed quadratic data]\label{cor:quadratic-polynomial}
Fix $b,c>0$ with $c>ba^2$, and let $\alpha_0(x)=c-b(x-a)^2$.
For every $N\ge1$ and $K\ge2$ there are globally strictly concave polynomials with
at least $N$ hyperbolic cycles such that
\[
 \alpha(0)=c-ba^2,\quad \alpha(a)=c,\quad
 \alpha''(a)=-2b,\quad
 \alpha^{(j)}(a)=0\ (3\le j\le K),
 \quad x_1=a+\sqrt{c/b}.
\]
They can be chosen arbitrarily close to $\alpha_0$ in $C^2$ on any
prescribed compact interval containing $[0,x_1]$.
\end{corollary}

\begin{remark}
Hyperbolicity also permits a small change in the predator mortality or
the linear predation coefficient after the construction. The cycles
persist while the break-even density moves away from the growth-rate
maximum. Thus the resulting oscillations persist in systems with a
hyperbolic coexistence equilibrium as well.
\end{remark}

\section{Cycle number, retained jets, and polynomial degree}
\label{sec:degree}

The degree in \cref{thm:exact-degree} is explicit and linear in the
number of cycles and the retained jet order.  Quantitative approximation
of a prescribed growth profile involves additional data.  This section
separates these two questions, gives necessary degree bounds, and makes
the approximation in \cref{prop:polynomial-interpolation} effective.
Throughout this section,
\[
 \norm{g}_{C^j(I)}=\max_{0\le i\le j}\sup_{x\in I}|g^{(i)}(x)|.
\]

\subsection{The degree forced by a center jet}

\begin{proposition}\label{prop:center-jet-degree}
Fix $\theta>0$ and $K\ge2$.  Any polynomial $P$ satisfying
$P''<0$ on $[0,\infty)$ and
$j_a^KP=j_a^KC_\theta$, where $C_\theta$ is the center profile in
\eqref{eq:theta-center}, has degree at least
\begin{equation}\label{eq:center-jet-degree}
 D_{\mathrm{jet}}=2\left\lceil\frac K2\right\rceil.
\end{equation}
If $c>\theta m(\mathsf H_{D_{\mathrm{jet}}}-1)$, this lower bound is attained
by an admissible globally strictly concave polynomial.  Here
$\mathsf H_j=\sum_{i=1}^j1/i$.
\end{proposition}

\begin{proof}
For $u=(x-a)/a$, the center germ is
\[
 C_\theta(x)=c+\theta m
       \sum_{n=2}^{\infty}\frac{(-1)^{n+1}}n u^n.
\]
Its derivative of every order $n\ge2$ at $a$ is nonzero.  Hence
$\deg P\ge K$.  If $K$ is odd and $\deg P=K$, the prescribed jet
determines $P$ completely, and its leading coefficient is positive.
Then $P''$ is positive for all sufficiently large $x$, contrary to
the hypothesis.  This proves \eqref{eq:center-jet-degree}.

For an even integer $d$, the Taylor polynomial
\[
 T_d(x)=c+\theta m\sum_{n=2}^d\frac{(-1)^{n+1}}n u^n
\]
satisfies
\[
 -T_d''(x)=\frac{\theta m}{a^2}
          \sum_{j=0}^{d-2}(j+1)(-u)^j>0.
\]
For $u<0$ every summand is nonnegative and the constant term is
positive.  For $u\ge0$, the sum is
\[
 \frac{1+d u^{d-1}+(d-1)u^d}{(1+u)^2}>0.
\]
Moreover, $T_d(a)=c$, $T_d'(a)=0$, and
$T_d(0)=c-\theta m(\mathsf H_d-1)$.  Taking $d=D_{\mathrm{jet}}$ proves
the attainment assertion under the stated height condition.
\end{proof}

Consequently, the explicit degree \eqref{eq:degree-bound} is
$D_{\mathrm{jet}}+2N+2$.  This is the degree cost of the construction
in \cref{thm:exact-degree}; it does not assert that this degree is
optimal among all profiles with $N$ cycles.  The height condition also
has a precise role.  For fixed $c>0$ one may choose $\theta$ sufficiently
small for each $N,K$, whereas fixing $\theta$ fixes the curvature of
the center jet and retains the condition
$c>\theta m(\mathsf H_D-1)$ in that construction.  Its two fixed endpoint
values are the values determined by the limiting polynomial in
\cref{thm:exact-degree}.  Approximation with arbitrary prescribed
admissible endpoint data is covered below by a data-dependent bound.

\subsection{A sharp lower bound from the left endpoint}

\begin{proposition}[The curvature budget at the left endpoint]
\label{prop:endpoint-degree-budget}
Let $P$ have degree $D\ge2$, and suppose
\[
 P''(x)<0\quad(x\ge0),\qquad
 P(a)=c,\quad P'(a)=0,\quad P''(a)=-\kappa<0,
 \quad P(0)=\alpha_0>0.
\]
Then
\begin{equation}\label{eq:endpoint-degree-budget}
 \frac{c-\alpha_0}{\kappa a^2}\ge b_D,
 \qquad
 b_D=
 \begin{cases}
 \displaystyle\frac4{D(D+2)},&D\text{ even},\\[4pt]
 \displaystyle\frac4{(D-1)(D+3)},&D\text{ odd}.
 \end{cases}
\end{equation}
In particular,
\begin{equation}\label{eq:endpoint-degree-inverse}
 D\ge\sqrt{1+\frac{4\kappa a^2}{c-\alpha_0}}-1.
\end{equation}
The constants $b_D$ are sharp infima under the stated shape, value,
slope, and curvature conditions, with the endpoint value allowed to
vary.  For the center curvature $\kappa=\theta m/a^2$, the denominator
on the left of \eqref{eq:endpoint-degree-budget} is $\theta m$.
\end{proposition}

\begin{proof}
Set $w=-P''$ and $q(t)=w(at)/\kappa$.  Then $q>0$ on $[0,\infty)$,
$q(1)=1$, and $\deg q=d=D-2$.  Integrating the curvature twice gives
\begin{equation}\label{eq:normalized-curvature-budget}
 \frac{c-\alpha_0}{\kappa a^2}=\int_0^1tq(t)\dd t.
\end{equation}
We first establish two elementary polynomial facts.

Every real polynomial nonnegative on $[0,\infty)$ can be written as
\begin{equation}\label{eq:halfline-squares}
 q(t)=A(t)^2+tB(t)^2,
 \qquad
 \deg A\le\lfloor d/2\rfloor,
 \quad \deg B\le\lfloor(d-1)/2\rfloor.
\end{equation}
To see this, factor $q$ over the reals.  Its positive real roots have
even multiplicity.  Apart from squares and a positive constant, the
factors are powers of $t$, factors $t+\lambda$ with $\lambda>0$, and
irreducible quadratics $(t-u)^2+v^2$ with $v\ne0$.  The first two
types have the required form.  For the last, put
$\rho=\sqrt{u^2+v^2}$ and use
\[
 (t-u)^2+v^2=(t-\rho)^2+2(\rho-u)t.
\]
The class is closed under multiplication because
\[
 (A^2+tB^2)(C^2+tE^2)=(AC-tBE)^2+t(AE+BC)^2.
\]
The degree bounds in \eqref{eq:halfline-squares} follow because
the leading coefficients of the two nonzero summands are positive.

For $r=1,2$ and any polynomial $p$ of degree at most $n$, one has
\begin{equation}\label{eq:weighted-endpoint-polynomial}
 \int_0^1t^rp(t)^2\dd t
 \ge\frac{p(1)^2}{(n+1)(n+r+1)}.
\end{equation}
Indeed, the Rodrigues polynomials
\[
 L_j^{(r)}(t)=\frac1{j!t^r}
   \frac{d^j}{dt^j}\bigl[t^{j+r}(t-1)^j\bigr],\qquad 0\le j\le n,
\]
have degree $j$, value one at $t=1$, and are orthogonal for the weight
$t^r$ on $[0,1]$.  Integration by parts $j$ times, followed by the
beta integral, gives
\[
 \int_0^1t^r\bigl(L_j^{(r)}(t)\bigr)^2\dd t
 =\frac1{2j+r+1}.
\]
Expanding $p=\sum_{j=0}^n a_jL_j^{(r)}$ and applying Cauchy--Schwarz
therefore yields
\[
 p(1)^2\le
 \left(\sum_{j=0}^n\frac{a_j^2}{2j+r+1}\right)
 \left(\sum_{j=0}^n(2j+r+1)\right)
 =(n+1)(n+r+1)\int_0^1t^rp(t)^2\dd t.
\]

If $d=2n$ with $n\ge1$, \eqref{eq:halfline-squares} and
\eqref{eq:weighted-endpoint-polynomial} give
\begin{align*}
 \int_0^1tq(t)\dd t
 &\ge\frac{A(1)^2}{(n+1)(n+2)}
       +\frac{B(1)^2}{n(n+2)}\\
 &\ge\frac{A(1)^2+B(1)^2}{(n+1)(n+2)}
 =\frac1{(n+1)(n+2)}.
\end{align*}
For $n=0$, $q=1$ and the same conclusion follows directly.
If $d=2n+1$, both $A$ and $B$ have degree at most $n$, so
\[
 \int_0^1tq(t)\dd t
 \ge\frac{A(1)^2}{(n+1)(n+2)}
       +\frac{B(1)^2}{(n+1)(n+3)}
 \ge\frac1{(n+1)(n+3)}.
\]
Substitution of $d=D-2$ proves \eqref{eq:endpoint-degree-budget}.
Since both parity-dependent bounds are at least $4/[D(D+2)]$,
\eqref{eq:endpoint-degree-inverse} follows.

For sharpness, define the endpoint reproducing kernel
\[
 K_n^{(r)}(t,1)=\sum_{j=0}^n(2j+r+1)L_j^{(r)}(t).
\]
Take, respectively, for even and odd $d$,
\[
 q(t)=\left[\frac{K_n^{(1)}(t,1)}{K_n^{(1)}(1,1)}\right]^2,
 \qquad
 q(t)=t\left[\frac{K_n^{(2)}(t,1)}{K_n^{(2)}(1,1)}\right]^2.
\]
These polynomials are
nonnegative on the entire half-line, have degree exactly $d$, satisfy
$q(1)=1$, and attain the corresponding bound for nonnegative curvature.
The polynomials
\[
 q_\varepsilon(t)=\frac{q(t)+\varepsilon}{1+\varepsilon},
 \qquad\varepsilon>0,
\]
are strictly positive on $[0,\infty)$, retain their degree and the
normalization at one, and approach the same bound.  Integrating
$P_\varepsilon''(x)=-\kappa q_\varepsilon(x/a)$ with
$P_\varepsilon(a)=c$, $P_\varepsilon'(a)=0$ gives admissible profiles
for all sufficiently small $\varepsilon$ whenever
$c>\kappa a^2b_D$.  This proves the claimed sharpness as an infimum
in the strictly concave class.
\end{proof}

The budget in \eqref{eq:normalized-curvature-budget} explains why
degree estimates retaining independently prescribed ecological values
must depend on dimensionless ratios such as
$(c-\alpha_0)/(\kappa a^2)$.  Additional derivatives in a prescribed
jet can impose further restrictions.

\subsection{The size of an arbitrary prescribed jet}

\begin{proposition}\label{prop:jet-size-degree}
Let $P$ have degree $D\ge2$, with $P''<0$ on $[0,\infty)$,
$P(a)=c>0$, $P'(a)=0$, and $P(0)>0$.  Put $n=D-2$.  Then, for
every $j\ge2$,
\begin{equation}\label{eq:jet-size-degree}
 |P^{(j)}(a)|\le
 \frac{4^{j-1}c}{a^j}n^{2j-4}(n+1)^2.
\end{equation}
For $j=2$, the factor $n^0$ is interpreted as one.  In particular,
\[
 -P''(a)\le\frac{4c(n+1)^2}{a^2},\qquad
 |P'''(a)|\le\frac{16c n^2(n+1)^2}{a^3}.
\]
\end{proposition}

\begin{proof}
For $w=-P''>0$,
\[
 \int_0^a xw(x)\dd x=c-P(0)<c.
\]
Hence $\int_Iw\le2c/a$ on $I=[a/2,a]$.  The reproducing kernel
for polynomials of degree at most $n$ on an interval of length $|I|$
has absolute value at most $(n+1)^2/|I|$.  To verify this, express
the kernel in shifted Legendre polynomials and use
$|P_j(t)|\le1$ for $-1\le t\le1$, together with
$\sum_{j=0}^n(2j+1)=(n+1)^2$.  Reproduction and positivity of $w$
give
\[
 \norm{w}_{C^0(I)}\le\frac{(n+1)^2}{|I|}\int_Iw
 \le\frac{4c(n+1)^2}{a^2}.
\]
Markov's polynomial inequality, scaled to $I$ \cite[eq.~(4)]{Sroka2022}, gives
$\norm{w'}_{C^0(I)}\le(4n^2/a)\norm{w}_{C^0(I)}$.
Iterating it $j-2$ times and bounding the intermediate degrees by $n$
proves \eqref{eq:jet-size-degree}.  Derivatives above the degree of
$P$ vanish, as required.
\end{proof}

\begin{corollary}\label{cor:no-uniform-arbitrary-jet-degree}
There is no degree bound depending only on $N,K,a,c$ for polynomial
realization of every admissible prescribed jet, already for $K=3$.
This remains true if the peak curvature is fixed and no approximation
condition is imposed.
\end{corollary}

\begin{proof}
Choose $\kappa>0$ with $c>\kappa a^2/2$, a smooth compactly supported
function $\psi$ with $\psi(0)=0$, $\psi'(0)\ne0$, and $\epsilon>0$
small enough that $\kappa+\epsilon\psi>0$.  For large $L$, set
\[
 w_L(x)=\kappa+\epsilon\psi(L(x-a)),\qquad
 A_L(x)=c-\int_a^x(x-z)w_L(z)\dd z.
\]
These profiles are globally strictly concave, have their maximum $c$
at $a$, and have the same curvature $A_L''(a)=-\kappa$.  Since
\[
 \int_0^a xw_L(x)\dd x=\kappa a^2/2+O(L^{-1}),
\]
their values at zero are positive for all sufficiently large $L$.
Their curvature is constant outside a bounded interval, so each has
a unique positive zero to the right of $a$.  However,
$|A_L'''(a)|=\epsilon L|\psi'(0)|\to\infty$.  Any polynomial with
the same three-jet must therefore have degree tending to infinity by
\cref{prop:jet-size-degree}, irrespective of any requested cycles.
\end{proof}

\subsection{The degree cost of approximation near a fixed focus}

\begin{proposition}\label{prop:degree-accuracy-focus}
Let $A$ be a fixed admissible polynomial of degree $D_0$, with maximum
at $a$, and suppose that the first nonzero odd term of
$A(x(s))-A(a)$ has degree $d\ge3$.  Let $I$ be a compact prey interval
whose interior contains $a$.  There are a neighborhood $U$ of the
coexistence equilibrium and a constant $C>0$ such that every polynomial
$P$ of degree $D$ satisfying
\[
 j_a^{d-1}P=j_a^{d-1}A,\qquad
 \norm{P-A}_{C^2(I)}\le\varepsilon
\]
and having a periodic orbit contained in $U$ obeys
\begin{equation}\label{eq:degree-accuracy-focus}
 \varepsilon\max\{D,D_0,1\}^{d-2}\ge C.
\end{equation}
Consequently, for sufficiently small $\varepsilon$,
$D\ge C_1\varepsilon^{-1/(d-2)}$.  For an admissible quadratic
$A(x)=c-b(x-a)^2$, this gives $D\ge C_1/\varepsilon$ when its
two-jet is retained and a cycle is required in the fixed neighborhood.
\end{proposition}

\begin{proof}
Reduce $I$, if necessary, to
$[a-\ell,a+\ell]\Subset(0,\infty)$.  Put $r=d-2$ and
$Q=P''-A''$, whose degree is at most
$n=\max\{D,D_0,2\}-2$.  The interior Bernstein inequality
\cite[eq.~(1)]{Sroka2022} reads
\[
 |Q'(x)|\le
 \frac{n\norm{Q}_{C^0(I)}}{\sqrt{\ell^2-(x-a)^2}}.
\]
Apply it successively on the intervals
$I_j=[a-\ell_j,a+\ell_j]$, where
\[
 \ell_j=\ell\left(1-\frac j{2r}\right),\qquad 0\le j\le r.
\]
Since $\ell_{j-1}^2-\ell_j^2\ge\ell^2/(2r)$, each step costs at
most $\sqrt{2r}\,n/\ell$.  Thus
\[
 \norm{Q^{(j)}}_{C^0(I_r)}
 \le\left(\frac{\sqrt{2r}\,n}{\ell}\right)^j
       \norm{Q}_{C^0(I)},\qquad 0\le j\le r.
\]
The case $n=0$ is immediate, since all derivatives of $Q$ vanish.
Combining these estimates with the assumed bounds for orders zero
and one gives
\begin{equation}\label{eq:interior-bernstein-iteration}
 \norm{P-A}_{C^d(I_r)}
 \le B_r\varepsilon\max\{D,D_0,1\}^{d-2},\qquad
 B_r=\max\{1,\sqrt{2r}/\ell\}^{r}.
\end{equation}
Choose a fixed $s$-interval whose image under $x=x(s)$ lies in $I_r$.
Composition with this analytic coordinate multiplies the $C^d$ bound
by a finite constant depending only on the coordinate and the interval;
it also preserves equality of the lower jets.  The no-cycle neighborhood
in \cref{prop:sharp-topology} therefore applies whenever the right-hand
side of \eqref{eq:interior-bernstein-iteration} is sufficiently small.
Its contrapositive proves \eqref{eq:degree-accuracy-focus}.
For the quadratic profile,
\[
 A(x(s))-c=-\frac{ba^2}{m}s^2
           -\frac{2ba^2}{3m^{3/2}}s^3+O(s^4),
\]
so $d=3$, giving the final assertion.
\end{proof}

The polynomial-baseline hypothesis is essential to this proof:
$P''-A''$ must be a polynomial before Bernstein's inequality can be
applied.  For an arbitrary smooth baseline, quantitative approximation
also requires control of its derivatives or its modulus of continuity.

\begin{proposition}\label{prop:oscillatory-baseline-degree}
Even with the entire germ at $a$, the values at $0$ and $a$, and the
positive zero fixed, there is a family of admissible smooth strictly
concave profiles for which polynomial $C^2$ approximation to a fixed
positive tolerance requires unbounded degree.
\end{proposition}

\begin{proof}
Start with $A(x)=c-\kappa(x-a)^2/2$, where $c>\kappa a^2/2$, and
write $b=a+\sqrt{2c/\kappa}$.  Choose disjoint compact intervals in
$(a,b)$, a smooth cutoff $0\le\chi\le1$ supported in the first and
equal to one on a nondegenerate interval $J$, and a nonzero nonnegative
smooth function $\psi$ supported in the second.  Set
\[
 \gamma_L=
 \frac{\int_a^b(b-x)\chi(x)\sin(Lx)\dd x}
      {\int_a^b(b-x)\psi(x)\dd x},\qquad
 w_L=\kappa+\frac\kappa4\bigl[\chi(x)\sin(Lx)-\gamma_L\psi(x)\bigr].
\]
Integration by parts gives $\gamma_L=O(L^{-1})$.  Thus $w_L>0$ for
large $L$.  Define
$A_L(x)=c-\int_a^x(x-z)w_L(z)\dd z$.  The supports lie away from
$a$, so every $A_L$ has the same germ at $a$ and the same value at
zero as $A$.  The definition of $\gamma_L$ gives $A_L(b)=0$.
Strict concavity makes $b$ its unique positive zero.

On $J$, $w_L=\kappa+\kappa\sin(Lx)/4$.  If
$\norm{P-A_L}_{C^2([0,b])}<\kappa/8$, then
$-P''-\kappa$ has alternating signs at the successive extrema of
$\sin(Lx)$ in $J$.  There are $L|J|/\pi+O(1)$ such extrema.
The intermediate value theorem forces at least that number minus one
of distinct zeros of $-P''-\kappa$.  Hence
$\deg P\ge L|J|/\pi-O(1)$, proving the assertion.
\end{proof}

\subsection{A quantitative Hermite--Bernstein construction}

We now give explicit sufficient degree bounds for a specified smooth
target and a specified approximation tolerance.  Both the finite jet
and the two endpoint values are imposed exactly, while strict concavity
holds on the entire half-line.

\begin{theorem}\label{thm:quantitative-polynomial-approximation}
Let $\alpha$ be admissible and globally strictly concave, with
$\alpha(a)=c$, $\alpha'(a)=0$, and positive zero $x_1>a$.  Fix
$R>x_1$, integers $K,L\ge2$, and $\varepsilon>0$.  The constants
defined below give an integer $n\ge1$ and a polynomial
$\widehat\alpha$ such that
\begin{gather}
 \widehat\alpha''(x)<0\quad(x\ge0),\qquad
 j_a^K\widehat\alpha=j_a^K\alpha,
 \qquad \widehat\alpha(0)=\alpha(0),\qquad
 \widehat\alpha(x_1)=0,\label{eq:quantitative-constraints}\\
 \norm{\widehat\alpha-\alpha}_{C^L([0,R])}\le\varepsilon,
 \qquad
 \deg\widehat\alpha\le2n+4\max\{K,L\}.
 \label{eq:hermite-bernstein-degree}
\end{gather}
All constants involve only finite derivatives, integrals, and norms of
the prescribed target on $[0,R]$.
\end{theorem}

Here are the constants and the construction.  Put
\[
 w=-\alpha'',\qquad
 0<\zeta<\min_{[0,R]}w,\qquad
 q=\sqrt{w-\zeta},\qquad H=\max\{K,L\}-2.
\]
Choose the smallest even integer $J>H$, and define
$g_0=(x-a)^J$, $g_1=(x-a)^{J+1}$.  For a continuous function $p$
and $t=(t_0,t_1)\in\R^2$, set
\[
 p_t=p(1+t_0g_0+t_1g_1),\qquad w_{p,t}=p_t^2+\zeta,
\]
\[
 \Phi(p,t)=
 \begin{pmatrix}
 \displaystyle\int_0^a xw_{p,t}(x)\dd x-[c-\alpha(0)]\\[5pt]
 \displaystyle\int_a^{x_1}(x_1-x)w_{p,t}(x)\dd x-c
 \end{pmatrix}.
\]
The matrix $J_0=D_t\Phi(q,0)$ is invertible: its first row has signs
$(+,-)$ and its second has signs $(+,+)$.  Let
\begin{align*}
 Q&=\norm{q}_{C^0([0,R])},& P_*&=Q+1,&
 B&=\sup_{[0,R]}(|g_0|+|g_1|),\\
 W&=\tfrac12\max\{a^2,(x_1-a)^2\},&
 \Lambda&=\norm{J_0^{-1}}_{\infty\to\infty},&
 A&=W(2Q+1),
\end{align*}
\begin{equation}\label{eq:bernstein-correction-constants}
 \begin{gathered}
 F=2AB,\qquad G=2WP_*^2B^2,\qquad
 \tau=\min\{1,(4\Lambda G)^{-1}\},\\
 \eta_0=\min\{1,(4\Lambda F)^{-1},\tau/(2\Lambda A)\},
 \qquad C_t=2\Lambda A.
 \end{gathered}
\end{equation}
For the differentiable estimate, define
\begin{align*}
 A_*&=\norm{q^{(H+1)}}_{C^0([0,R])}
       \max_{0\le j\le H}\frac{R^{H-j+1}}{(H-j)!},\\
 Q_H&=\norm{q}_{C^H([0,R])},\\
 B_H&=\max_{0\le j\le H}\sum_{\ell=0}^j\binom j\ell
       \left(\norm{g_0^{(j-\ell)}}_{C^0([0,R])}
            +\norm{g_1^{(j-\ell)}}_{C^0([0,R])}\right),\\
 C_{q,H}&=1+(Q_H+1)C_tB_H,\\
 C_H&=\max\{1,R,R^2/2\}\,2^HC_{q,H}(2Q_H+C_{q,H}).
\end{align*}
Finally choose
\begin{equation}\label{eq:bernstein-n-choice}
 \eta=\min\{\eta_0,\varepsilon/C_H\},\qquad
 n=\max\left\{1,\left\lceil(A_*/\eta)^2\right\rceil\right\}.
\end{equation}
The extra lower bound $n\ge1$ includes the case $A_*=0$.

\begin{proof}[Proof of \cref{thm:quantitative-polynomial-approximation}]
Let $B_ng$ be the degree-$n$ Bernstein polynomial of
$g=q^{(H)}$ on $[0,R]$.  If $Z$ has the binomial distribution with
parameters $n$ and $x/R$, then
$B_ng(x)=\mathbb E[g(RZ/n)]$.  The Lipschitz bound and
Cauchy--Schwarz give
\[
 |B_ng(x)-g(x)|
 \le\norm{q^{(H+1)}}_{C^0}\sqrt{\frac{x(R-x)}n}
 \le\frac{R}{2\sqrt n}\norm{q^{(H+1)}}_{C^0}.
\]
Subtract the error at $a$, and integrate the resulting polynomial
$H$ times, using the exact derivatives of $q$ at $a$ as the integration
constants.  The resulting polynomial $p_n$ has degree at most $n+H$,
retains $j_a^Hq$, and satisfies
\begin{equation}\label{eq:bernstein-hermite-errors}
 \norm{p_n^{(j)}-q^{(j)}}_{C^0([0,R])}
 \le\frac{R^{H-j+1}}{(H-j)!\sqrt n}
       \norm{q^{(H+1)}}_{C^0([0,R])},\qquad 0\le j\le H.
\end{equation}
For $H=0$, this just means the Bernstein polynomial corrected by a
constant.  Thus \eqref{eq:bernstein-n-choice} ensures
$\norm{p_n-q}_{C^H}\le\eta$.

We next solve the two moment equations with quantitative control.
Write $p=p_n$.  Since $\eta\le1$, one has $\norm{p}_{C^0}\le P_*$.
The moment residual satisfies
\[
 \norm{\Phi(p,0)}_\infty\le W(2Q+1)\eta=A\eta.
\]
For $\norm{t}_\infty\le\tau$, differentiating the moments gives
\[
 \norm{D_t\Phi(p,t)-J_0}_{\infty\to\infty}
 \le 2W(2Q+1)B\eta+2WP_*^2B^2\tau
 =F\eta+G\tau.
\]
Consequently, the map
$\mathcal T(t)=t-J_0^{-1}\Phi(p,t)$ has Lipschitz constant at most
$1/2$ on the closed $\tau$-ball.  Also
$\norm{\mathcal T(0)}_\infty\le\Lambda A\eta\le\tau/2$,
so the ball is invariant.  The contraction theorem gives a fixed point
with
\begin{equation}\label{eq:quantitative-moment-solution}
 \Phi(p,t)=0,\qquad \norm{t}_\infty\le2\Lambda A\eta=C_t\eta.
\end{equation}

The product rule, the definition of $B_H$, and
\eqref{eq:quantitative-moment-solution} yield
\[
 \norm{p_t-q}_{C^H}\le
 \eta+(Q_H+1)C_tB_H\eta=C_{q,H}\eta.
\]
Using $\norm{uv}_{C^H}\le2^H\norm{u}_{C^H}\norm{v}_{C^H}$,
we obtain
\[
 \norm{p_t^2-q^2}_{C^H}
 \le2^HC_{q,H}(2Q_H+C_{q,H})\eta.
\]
Define the growth polynomial by
\[
 \widehat\alpha(x)=c-\int_a^x(x-z)\bigl[p_t(z)^2+\zeta\bigr]\dd z.
\]
Its second derivative is negative on the whole half-line.  Integrating
the preceding error estimate twice, with matching value and slope at
$a$, gives
\[
 \norm{\widehat\alpha-\alpha}_{C^{H+2}([0,R])}
 \le C_H\eta\le\varepsilon.
\]
Because $J>H$, multiplication by $1+t_0g_0+t_1g_1$ retains the jet of
$p_n$ through order $H$.  Squaring then retains the curvature jet,
and integration retains the growth jet through order $H+2\ge K$.
The two zero moments give the values at $0$ and $x_1$ exactly.
This proves \eqref{eq:quantitative-constraints} and the approximation
assertion.

Finally,
\[
 \deg p_t\le n+H+J+1,\qquad
 \deg\widehat\alpha\le2n+2H+2J+4.
\]
Since the smallest even integer $J>H$ satisfies $J\le H+2$,
the last expression is at most
$2n+4H+8=2n+4\max\{K,L\}$, proving
\eqref{eq:hermite-bernstein-degree}.
\end{proof}

For a specified target with a finite family of hyperbolic cycles, one
may take $L=2$ and choose $\varepsilon$ below a persistence tolerance
for those cycles.  An exact-count argument additionally specifies the
required displacement margins outside the cycle neighborhoods and the
finite-jet condition near the equilibrium; the higher-$L$ form of
\cref{thm:quantitative-polynomial-approximation} supplies the needed
approximation without losing the endpoint or concavity constraints.
The degree depends explicitly on these tolerances and on the derivatives
of the target.  \Cref{cor:no-uniform-arbitrary-jet-degree,prop:degree-accuracy-focus,prop:oscillatory-baseline-degree}
show why such dependence cannot generally be removed.

\section{Infinitely many cycles in one smooth profile}
\label{sec:infinite}

The finite realization theorem can be iterated. The central issue is
persistence: later perturbations supported at smaller values of $|s|$
still affect the outer cycles, because those cycles also cross the
strip where $s$ is small. We choose the later perturbations so that
their combined $C^1$ norm remains within the persistence neighborhood
of every previously selected cycle.

\begin{proof}[Proof of \cref{thm:main-infinite}]
Choose a globally strictly concave extension $\alpha_b$ of
\eqref{eq:center-profile} by \cref{lem:concave-extension}, with
$\alpha_b(0)>0$. Its positive zero is denoted by $x_1$. Restrict the
coordinate patch to a compact interval $I\Subset(0,x_1)$ containing $a$,
on which $\alpha_b=\alpha_{\mathrm{cen}}$.
The normalization at the end of \cref{sec:normal-form} permits us to
work with $c=1$. For general $c$, a perturbation $R(u)$ in the normalized
coordinate $u=s/\sqrt c$ corresponds to the growth perturbation
$cR(s(x)/\sqrt c)$; flatness, smallness, and the following persistence
argument are unchanged.

In the Duffing coordinates of \cref{sec:moments}, write
\[
 s'=-Y+R(s),\qquad
 Y'=s-\frac{s^3}{2}+sR(s),\qquad
 K(s,Y)=\frac{Y^2}{2}+U(s),\quad
 U(s)=\frac{s^2}{2}-\frac{s^4}{8}.
\]
Choose $r_1>0$ so small that $|s|\le r_1$ lies inside the coordinate
patch and $U$ is strictly increasing on $[0,r_1]$.

\emph{One insertion.}
Suppose that the current perturbation $R_*$ vanishes on $|s|\le r$.
Choose a regular oval $K=h_*$ whose maximal $|s|$ is less than $r/4$,
and a compact interval $E$ about $h_*$ whose ovals all have
maximal $|s|<r/2$. The ratio $J_1/J_0$ has positive derivative near
zero, since
\[
 J_0(h)=3\pi h^2(1+O(h)),\qquad
 J_1(h)=5\pi h^3(1+O(h)).
\]
For sufficiently small $h_*$, the odd polynomial
\[
 P(s)=s^3\left(s^2-\frac{J_1(h_*)}{J_0(h_*)}\right)
\]
has a Melnikov function $M(h)=\oint_{K=h}P(s)\,dY$ with a simple
zero at $h_*$. Shorten $E$ so that $M'$ is positive on $E$ and $M$
has opposite signs at its endpoints.

Let $\chi_o$ be a smooth even cutoff taking values in $[0,1]$, equal
to one on $|s|\le r/2$, and supported in $|s|<3r/4$.
Let $\chi_\delta$ be another such cutoff, zero on $|s|\le\delta$,
and one on $|s|\ge2\delta$. The function
$G_\delta=\chi_o\chi_\delta P$ has a Melnikov function converging
to $M$ in $C^1(E)$ as $\delta\downarrow0$. Here is an explicit
estimate. If $A(h)>0$ is defined by $U(A(h))=h$, then for odd $G$,
\begin{equation}\label{eq:cutoff-moment}
 \oint_{K=h}G(s)\,dY
 =4\int_0^{A(h)}
 \frac{G(s)U'(s)}{\sqrt{2(h-U(s))}}\,ds.
\end{equation}
The cutoff changes this integral only on $[0,2\delta]$. For $h\in E$
the denominator stays away from zero there, whereas
$P(s)U'(s)=O(s^4)$. The integral difference, and its derivative in
$h$, are therefore $O(\delta^5)$. Thus, for small fixed $\delta$,
the cutoff moment still has a simple zero inside $E$.

For every sufficiently small nonzero $\varepsilon$, the perturbation
$R_*+\varepsilon G_\delta$ consequently creates a hyperbolic cycle
near that oval. This follows from the $C^1$ return-map expansion
\[
 \Delta(h,\varepsilon)
 =\varepsilon\oint_{K=h}G_\delta(s)\,dY+O(\varepsilon^2).
\]
The new perturbation remains zero on $|s|\le\delta$, and its
amplitude can be made arbitrarily small in any prescribed finite
collection of derivative norms.

\emph{Diagonal construction.}
Let $H_n=\varepsilon_nG_n$ and $R_n=\sum_{j=1}^nH_j$.
Choose the insertion bands successively so that
\[
 \supp H_n\subset\{\delta_n\le|s|<3r_n/4\},\qquad
 r_{n+1}<\min(\delta_n/2,r_n/4).
\]
The next insertion is then always made in an exact center region.
Choose the associated energy intervals, and compact annular
neighborhoods $V_n$ of the inserted cycles, pairwise disjoint and
converging to the origin.

After stage $n$, choose $\eta_n>0$ such that any change of $R_n$ of
$C^1([-r_1,r_1])$ norm less than $\eta_n$ preserves a hyperbolic cycle
in $V_n$, with the same stability. This is possible by hyperbolic
periodic-orbit persistence. At every later insertion choose the nonzero
amplitude so small that
\begin{equation}\label{eq:diagonal-budget}
 \|H_n\|_{C^{n+2}([-r_1,r_1])}
 \le 2^{-n-2}\min\{1,\kappa,\eta_1,\ldots,\eta_{n-1}\},
\end{equation}
where the absent persistence radii at the first stage are omitted.
Cycle creation places no lower positive bound on the amplitude, so
these constraints are compatible with every insertion.

For each fixed derivative order, the tail of
\eqref{eq:diagonal-budget} is summable. Hence $R=\sum_{n\ge1}H_n$
converges in $C^\infty$. Each summand vanishes near zero, and therefore
$R^{(j)}(0)=0$ for every $j$. For every fixed $n$,
\[
 \|R-R_n\|_{C^1}
 \le\sum_{j>n}\|H_j\|_{C^1}<\eta_n.
\]
Thus the limiting system retains a hyperbolic cycle in every $V_n$.
They are distinct, surround the same equilibrium, and converge to it.

\emph{Preservation of concavity.}
Composition with the fixed energy coordinate is bounded in $C^2$ on
$I$. Choose $\kappa$ sufficiently small that the total growth-rate
perturbation has second derivative of absolute value less than
$\tfrac12\min_I(-\alpha_b'')$. Add this perturbation to $\alpha_b$
on the patch, extending it by zero outside. It is supported strictly
inside the patch. The resulting global $\alpha$ is smooth and strictly
concave, and has exactly the full jet of $\alpha_{\mathrm{cen}}$ at
$a$. Its value at zero and its positive zero $x_1$ are unchanged.
The coordinate changes and positive changes of time preserve the
hyperbolicity and nesting of the cycles.
\end{proof}

\begin{corollary}[Nonanalyticity and limiting periods]
The profile in \cref{thm:main-infinite} is nonanalytic at $a$.
The original-time periods $T_n$ and nontrivial Floquet multipliers
$\mu_n$ of its shrinking cycles satisfy
\[
 T_n\longrightarrow\frac{2\pi}{\sqrt{mc}},\qquad
 \mu_n\longrightarrow1.
\]
\end{corollary}
\begin{proof}
An analytic profile with the specified full jet would equal
$\alpha_{\mathrm{cen}}$ near $a$ and have a center neighborhood,
contradicting the presence of isolated cycles approaching the
equilibrium. The linearization in the original time has eigenvalues
$\pm i\sqrt{mc}$. On shrinking circles the angular flow converges
uniformly to that of the linear oscillator, which gives the period
limit. The multiplier limit follows from the divergence formula,
since the divergence tends to its equilibrium value zero and the
periods stay bounded.
\end{proof}

Individual cycles are hyperbolic, but the family is not uniformly
hyperbolic near its accumulation point. The polynomial approximation
of \cref{sec:global} preserves any finite selected subfamily; it does
not retain this entire infinite family in one polynomial model.

\section{Fixed nonlinear responses and an elasticity threshold}
\label{sec:responses}

The localization argument allows the functional response to be fixed
in a considerably larger class. Consider
\begin{equation}\label{eq:general-response}
 \dot x=x\alpha(x)-p(x)y=p(x)(h(x)-y),\qquad
 \dot y=yg(x),\qquad h(x)=\frac{x\alpha(x)}{p(x)}.
\end{equation}
Here $p,g$ are fixed smooth functions on the positive prey axis,
$p(x)>0$ there, and $a>0$ is a simple predator break-even point:
$g(a)=0$, $g'(a)>0$. Smooth extension to the boundary may be imposed
when required for the ecological model; all the cycles below stay in
the interior. The usual conversion relation is $g=kp-m$.

The classical generalized Filippov transformation
\cite[\S3]{GasullGuillamon1995} is
\begin{equation}\label{eq:general-coordinate}
 s(x)=\sgn(x-a)\sqrt{2\int_a^x\frac{g(u)}{p(u)}\,du},
 \qquad v=\log(y/c),\qquad c=h(a)>0.
\end{equation}
Near $a$, $s$ is smooth and increasing, with
$s'(a)=\sqrt{g'(a)/p(a)}$. Since $ss'=g/p$, the time factor
$d\tau/dt=p(x)s'(x)=g(x)/s(x)$ is positive and gives
\[
 s'=h(x(s))-ce^v,\qquad v'=s.
\]
Thus the previous canonical constructions prescribe the prey isocline
$h$. To control the actual per-capita rate $\alpha=(p/x)h$, an additional
condition is needed.

Define the response elasticity by
\[
 \mathcal E_p(x)=\frac{xp'(x)}{p(x)}.
\]

\begin{theorem}[Strictly concave realization below elasticity two]
\label{thm:elasticity}
If $\mathcal E_p(a)<2$, then for every $N\ge1$ there is a smooth
globally strictly concave per-capita growth rate $\alpha$, positive
at zero, with a unique positive maximum and a positive carrying
capacity, for which \eqref{eq:general-response} has at least $N$
hyperbolic positive limit cycles near the coexistence equilibrium
at $x=a$.

Conversely, a globally strictly concave $\alpha$ with $\alpha(0)>0$
can have a nonhyperbolic coexistence equilibrium at this simple
break-even point only if $\mathcal E_p(a)<2$.
\end{theorem}

\begin{proof}
Put $r(x)=p(x)/x$. For sufficiency, first prescribe locally
\[
 \alpha_{\mathrm{loc}}(x)
 =r(x)\left[c-\frac12s(x)^2\right].
\]
At $a$ this function satisfies
\begin{align*}
 \alpha_{\mathrm{loc}}''(a)
 &=c r''(a)-r(a)\frac{g'(a)}{p(a)}
   =c r''(a)-\frac{g'(a)}a,\\
 \alpha_{\mathrm{loc}}(a)-a\alpha_{\mathrm{loc}}'(a)
 &=c\left[\frac{2p(a)}a-p'(a)\right]>0.
\end{align*}
Choose $c>0$ sufficiently small that the second derivative is negative,
and restrict to an interval on which strict concavity holds. The
canonical isocline is the explicit center $h=c-s^2/2$.
The normalization $s=\sqrt c\,u$ reduces it to \cref{sec:moments}.
Choose $N$ sufficiently small target energies so that all corresponding
ovals project strictly inside this interval. The moment interpolation
theorem gives $N$ simple Melnikov zeros. A sufficiently small nonzero
amplitude creates $N$ hyperbolic cycles, while preserving the two
strict inequalities above and local strict concavity.

For the extension, choose in advance an interval so short that the
weighted curvature integral on the left in the proof of
\cref{lem:concave-extension} is less than half the displayed positive
quantity. Then choose the ovals inside a smaller interval and the
perturbation sufficiently small. The same extension construction
retains the entire prey projection of these cycles. It produces a
global strictly concave function with $\alpha(0)>0$, a positive
maximum, and a positive right zero, without changing those cycles.

For necessity, the Jacobian at $(a,h(a))$ has trace $p(a)h'(a)$ and
determinant $p(a)h(a)g'(a)>0$. Nonhyperbolicity therefore implies
$h'(a)=0$. Strict concavity gives
\[
 x\alpha'(x)<\alpha(x)-\alpha(0)\qquad(x>0).
\]
On the other hand,
\begin{equation}\label{eq:isocline-derivative}
 h'(x)=\frac{x\alpha'(x)+(1-\mathcal E_p(x))\alpha(x)}{p(x)}.
\end{equation}
At $a$, the condition $h'(a)=0$ consequently yields
\[
 (2-\mathcal E_p(a))\alpha(a)>\alpha(0)>0,
\]
which proves $\mathcal E_p(a)<2$.
\end{proof}

The maximum of $\alpha$ need not occur at $a$ for a nonlinear
response. In the local center construction,
$\alpha'(a)=c(p(x)/x)'|_{x=a}$. Thus the fixed-response statement
distinguishes the maximum of per-capita growth from the maximum of
the prey isocline.

\begin{proposition}[A global exclusion condition]
\label{prop:elasticity-exclusion}
Suppose $\alpha$ is concave, $\alpha(0)>0$, and has a positive zero
$x_1$. If $\mathcal E_p(x)\ge2$ for every $0<x<x_1$, then
\eqref{eq:general-response} has no positive periodic orbit, for
any smooth function $g$.
\end{proposition}
\begin{proof}
Concavity and $\alpha(0)>0$ imply $\alpha>0$ on $(0,x_1)$ and
$\alpha<0$ to the right of $x_1$. At the maximum prey coordinate
of a positive periodic orbit, $x\alpha(x)=p(x)y>0$; thus every
such orbit is contained in $0<x<x_1$. By concavity and
\eqref{eq:isocline-derivative}, throughout this strip
\[
 h'(x)\le
 \frac{(2-\mathcal E_p(x))\alpha(x)-\alpha(0)}{p(x)}<0.
\]
For the Dulac multiplier $B(x,y)=1/[p(x)y]$, the divergence of the
multiplied field is $h'(x)/y<0$. The strip is simply connected, so
the Bendixson--Dulac criterion excludes positive periodic orbits.
\end{proof}

The local condition at $a$ and the global exclusion condition have
different scopes. The single inequality $\mathcal E_p(a)\ge2$
precludes a nonhyperbolic coexistence equilibrium under the stated
concavity assumptions; it does not by itself exclude distant cycles.

\begin{center}
\begin{tabular}{lll}
\toprule
Fixed response $p(x)$ & Elasticity $\mathcal E_p(x)$ & Local criterion\\
\midrule
$\beta x$ & $1$ & Always satisfied\\[2pt]
$Mx/(K+x)$ & $K/(K+x)<1$ & Always satisfied\\[2pt]
$Mx^2/(K^2+x^2)$ & $2K^2/(K^2+x^2)<2$ & Always satisfied\\
\bottomrule
\end{tabular}
\end{center}
Here $M,K>0$. Each row admits the realization theorem at any positive
simple break-even point. In particular, varying the response function
is unnecessary for these local many-cycle constructions: it can be
fixed in advance.

\section{Algebraic verification and numerical illustrations}
\label{sec:computations}

The constructions above are analytic existence and counting proofs.
The separate computational supplement contains exact symbolic checks
of selected instances of the degree construction and numerical
illustrations of the Abelian-integral interpolation.

\subsection{Exact algebra for the degree construction}

The script
\texttt{quantitative\_computations/verify\_quantitative\_algebra.py}
constructs $A_D$, $Q_j$, and $b_j$ with exact symbolic arithmetic for
the six pairs $(N,K)$ in \cref{tab:degree-examples}. It verifies the
degree and jet identities, the lowest nonzero order of every $Q_j$,
the harmonic-moment identity \eqref{eq:polynomial-target-M}, the
curvature formula \eqref{eq:taylor-curvature}, and the signed Taylor
remainder. The same-degree correction is checked against its two
endpoint equations and its vanishing order at $a$. The degree-six
example is recorded separately with rational coefficients.

The outputs contain every polynomial and coefficient, a degree table,
and the individual verification results. These checks verify
algebraic identities for the six selected pairs $(N,K)$. The existence of a
sufficiently small parameter interval, and the exclusion of all
additional periodic orbits on that interval, are supplied by the
analytic proof of \cref{thm:exact-degree}.

\subsection{Moment interpolation for three and four cycles}

The following computations illustrate the regular-annulus moment
interpolation and locate selected cycles by direct integration. They
use floating-point arithmetic and do not supply a certified global
cycle count at the displayed parameter value.

Set $k=m=\beta=c=1$ and use the local profile
\begin{equation}\label{eq:numerical-profile}
 \alpha(x)=1-\frac{s(x)^2}{2}+\delta s(x)^3P_N(s(x)^2),
 \qquad s(x)=\sgn(x-1)\sqrt{2(x-1-\log x)}.
\end{equation}
Write $P_N(z)=\sum_{j=0}^Nb_jz^j$ and normalize $b_N=-1$.
For $N=3$, prescribe Melnikov zeros at $0.05,0.10,0.15$; for
$N=4$, prescribe them at $0.04,0.08,0.12,0.16$. Solving
$\sum b_jJ_j(h_i)=0$ with 80 decimal digits gives approximately
\begin{align*}
 P_3(z)={}&0.00462584243209378
 -0.0975516389901764z+0.575793634905719z^2-z^3,\\
 P_4(z)={}&-0.000734820723917012
 +0.0220639437260988z-0.209685998923226z^2\\
 &\quad+0.783964939740499z^3-z^4.
\end{align*}
The complete coefficients are included in the accompanying CSV and
JSON files. Independent quadrature of the defining moment integral
agrees with \eqref{eq:hypergeom} with a computed relative discrepancy below
$3.2\times10^{-81}$ at the check energy $h=0.117$.
\Cref{fig:melnikov} shows the prescribed zeros.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/melnikov_prescribed_zeros.pdf}
\caption{The interpolating Melnikov functions for three and four
selected cycles. Each is divided by $h^2$ and then by its maximum
absolute value on the displayed interval. These positive normalizations
preserve zeros and their crossing signs. Filled blue markers indicate
the attracting branches for positive $\delta$; open orange markers
indicate repelling branches.}
\label{fig:melnikov}
\end{figure}

\subsection{Direct return maps and multipliers}

To integrate the system efficiently, put $q=y-1$ and $p=s\sqrt y$.
Here $p$ denotes an oscillator coordinate. With
$d\sigma/d\tau=\sqrt{1+q}$, the exact equations are
\begin{equation}\label{eq:numerical-oscillator}
 \frac{dq}{d\sigma}=p,\qquad
 \frac{dp}{d\sigma}=-q+
 \delta\frac{p^3}{(1+q)^{3/2}}
 P_N\!\left(\frac{p^2}{1+q}\right).
\end{equation}
Starting at $q=0$, $p=\sqrt{2h}>0$, use the next positive crossing
of $q=0$ to define the return map in the coordinate $h=p^2/2$.
Its fixed points are found by bracketed scalar root searches.
The transverse multiplier is computed by integrating the divergence
of \eqref{eq:numerical-oscillator} over the periodic orbit. An
independent calculation in the original variables uses
\[
 \log\mu=\int_\Gamma x\alpha'(x)\,dt.
\]
This formula follows by integrating the full divergence and using
$\int(\alpha(x)-y)dt=\int(x-1)dt=0$ on a periodic orbit.

For $\delta=0.1$, the results are in \cref{tab:cycles}. These examples
keep the interpolating coefficients fixed as $\delta$ changes; their
actual section positions therefore differ slightly from the prescribed
first-order energies. The exact placement construction of
\cref{sec:moments} would additionally adjust those coefficients.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{ccrll}
\toprule
$N$ & Target $h_i$ & Actual section energy & Multiplier $\mu$ & Stability\\
\midrule
3 & 0.05 & 0.0499999109 & 0.999918785905 & Attracting\\
3 & 0.10 & 0.1000002816 & 1.000183252618 & Repelling\\
3 & 0.15 & 0.1499988200 & 0.999059900849 & Attracting\\
\midrule
4 & 0.04 & 0.0400000066 & 1.000007729473 & Repelling\\
4 & 0.08 & 0.0799999857 & 0.999988415660 & Attracting\\
4 & 0.12 & 0.1200000385 & 1.000029541335 & Repelling\\
4 & 0.16 & 0.1599998569 & 0.999819716489 & Attracting\\
\bottomrule
\end{tabular}
\caption{Numerically located fixed points of the exact return map
for $\delta=0.1$. Energies are rounded to ten decimal places.
The computed multipliers indicate alternating stability.
The calculations use floating-point arithmetic without interval bounds.}
\label{tab:cycles}
\end{table}

The DOP853 integrations were repeated with two controls:
$(\mathrm{rtol},\mathrm{atol},\mathrm{max\_step})
=(2\cdot10^{-12},2\cdot10^{-14},0.075)$ and
$(5\cdot10^{-14},2\cdot10^{-15},0.02)$.
The largest change in a section energy was below $10^{-11}$;
the largest multiplier change was below $10^{-13}$.
The two divergence calculations of $\log\mu$ agreed to within
$2\times10^{-15}$.

To recover the original prey coordinate, the code uses
\[
 x=-W_0(-e^{-1-s^2/2})\quad(s<0),\qquad
 x=-W_{-1}(-e^{-1-s^2/2})\quad(s>0),
\]
with a local inverse series near the branch point. The original
predator coordinate is $y=1+q$. The three selected cycles in these
coordinates are shown in \cref{fig:three-cycles}.

\begin{figure}[htbp]
\centering
\includegraphics[width=.78\linewidth]{figures/three_cycles_original_coordinates.pdf}
\caption{Three numerically located limit cycles in the original
positive quadrant for the local profile \eqref{eq:numerical-profile}.
Solid blue curves are attracting, the dashed orange curve is repelling,
and arrows show the flow direction. All surround $E=(1,1)$.}
\label{fig:three-cycles}
\end{figure}

\subsection{Shape checks and reproduction}

The analytic expression for $\alpha''$ was evaluated on intervals
slightly larger than the cycles' prey projections. A grid of 50,001
points, together with the peak point and local extremum refinement,
gave the estimates
\[
\begin{array}{c|c|c}
N&\text{checked prey interval}&\text{estimated maximum of }\alpha''\\\hline
3 &[0.5086701260,\,1.7083293776]&-0.3636065093\\
4 &[0.4945100775,\,1.7384221971]&-0.3383078145.
\end{array}
\]
These are numerical checks of local strict concavity. The global
smooth and polynomial shape conclusions rest on the extension and
approximation proofs, not on this grid. In particular,
\eqref{eq:numerical-profile} contains $\log x$ and is not itself
claimed to be the final growth law at $x=0$ or for arbitrarily large
$x$. The local profiles and their second derivatives appear in
\cref{fig:concavity}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/local_growth_and_concavity.pdf}
\caption{The local growth profiles in the three-cycle and four-cycle
examples, together with their analytically evaluated second derivatives
on the checked intervals. The two growth curves are visually close.
This figure illustrates strict concavity locally; the global
realization is supplied by the analytic construction.}
\label{fig:concavity}
\end{figure}

The separate computational supplement contains
\texttt{computations/reproduce\_cycles.py}, instructions, all
coefficients and cycle samples, and editable figure sources.
Running the script with Python~3.10 or later, NumPy, SciPy, mpmath,
Matplotlib, and a LaTeX installation recreates the numerical outputs
and figures. The supplied results
record the software versions, solver settings, and all sensitivity
comparisons. No numerical assertion is used to prove the existence,
density, cyclicity, or infinite-cycle theorems.

\clearpage
\section{Further questions}
\label{sec:questions}
The construction gives the sufficient degree
$D=2N+2\lceil K/2\rceil+2$ for its chosen center jet. The
jet-only lower bound is $2\lceil K/2\rceil$, and the endpoint budget
and the sizes of higher derivatives give additional independent
obstructions. Determining the smallest degree compatible with all
these data, or a sharp global cycle bound at a fixed polynomial degree,
requires further information beyond the three-scale construction.

A separate problem is to impose independently specified low-density
growth, carrying capacity, and focus jets while requiring a global
exact count. The parity law is necessary when the focus stability is
fixed. The arbitrary-data approximation theorem realizes any finite
lower bound on the number of cycles, whereas the exact-count theorems
use center jets and compatible global reference profiles. A
classification of exact realization for arbitrary prescribed data
would connect these two forms of flexibility.

The explicit coefficients and concavity inequalities also permit
quantitative work on the small-parameter range. The present proof
gives $\rho_0>0$ by compactness and uniform return-map estimates.
Certified bounds on $\rho_0$, return-map remainders, and multiplier
separation would turn the symbolic families into finite numerical
certificates at selected parameter values. The high-order focus
makes these estimates more demanding as $N$ or $K$ increases.

\phantomsection

\end{document}